\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Random matrices and facets in lead crystals}
\author{Claude 5.6 and Teo 2.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
A small crystal of lead has flat facets, joined to rounded parts, and the rounded parts are made of steps of atomic height, which are random curves. By a theorem of Ferrari, Pr\"ahofer and Spohn, when the steps do not interact, except for the fact that they cannot cross, the step which borders the facet fluctuates as the biggest eigenvalue of a Gaussian Hermitian matrix, and the first experiments on this were done on lead. But the steps of a real crystal repel each other, with an energy $A/r^2$ at distance $r$. In an exactly solvable model, this leads to random matrices with parameter $\beta=1+\sqrt{1+4\gamma A/(kT)^2}$, where $\gamma$ is the stiffness, and near the facet to the Airy line ensemble with this parameter. We prove that this ensemble has a Gibbs property, given by the same repulsion $A/r^2$, under a uniform force, and that for $\beta>2$ it is uniquely determined by it, among the families of curves which stay close to the zeros of the Airy function. We find exact formulas for the average repulsion between the steps, at the edge and far from it, with the same factor $\beta/(\beta-2)$, and for the correlations of the forces along the steps. We show that the probability for a terrace to be smaller than $\varepsilon$ is of order $\varepsilon^{\beta+1}$, uniformly over the terraces, and that the average width of each terrace has a lower bound which does not depend on the temperature. For lead the measured repulsion gives $\beta$ between $4$ and $7$, instead of $2$. The fluctuations of the edge are then almost the same as without repulsion, but the first terraces are up to 2 times wider, and much more regular, and we explain how this could be seen on images of one facet.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

When a small piece of lead is kept for some days at a constant temperature, below the melting point, it takes the shape which minimizes its surface energy. This shape has flat facets, and between them it is rounded. At the atomic scale the rounded parts are staircases: there are flat terraces, separated by steps having the height of one atom, and when going away from a facet the terraces become narrower and narrower. Lead is a favorite metal for such studies, because its atoms move fast, and equilibrium can be reached. The shape of small lead crystals was measured by Rottman, Wortis, Heyraud and M\'etois \cite{rwh}, and then by Bonzel and his collaborators \cite{asb}, \cite{bys}, \cite{nbe}, who confirmed the law of Pokrovsky and Talapov \cite{pta}, saying that near a facet the height decreases as $x^{3/2}$, where $x$ is the distance to the facet.

Since the atoms move all the time, each step is a random curve, and these curves do not cross. As explained by Ferrari, Pr\"ahofer and Spohn \cite{fps}, \cite{fsp}, this is where random matrices appear. If there is no other interaction between the steps, then their positions along a line are as the eigenvalues of a Gaussian Hermitian matrix, and the first step, the one which borders the facet, is as the biggest eigenvalue. It fluctuates by $R^{1/3}$, for a facet of size $R$, with the law of Tracy and Widom \cite{tw1}, while a step which is alone on a surface fluctuates by $R^{1/2}$. The first experiments on this were done by Degawa and her collaborators \cite{dsc}, by looking at small lead crystals with a scanning tunneling microscope. They measured how the first step moves in time, and found an exponent which is not that of a step which is alone.

However, the steps of lead do interact. Each step deforms the crystal around it, and because of this 2 steps at distance $r$ repel each other, with an energy $A/r^2$ per unit of length, as found by Marchenko and Parshin \cite{mpa}. For lead the constant $A$ was measured in \cite{nbe}. Far from the facets, it is known since the work of L\"assig \cite{las} and of Einstein and Pierre-Louis \cite{epi} that this leads to the quantum particles of Calogero \cite{cal} and Sutherland \cite{sut}, and to random matrices with a parameter $\beta$ bigger than $2$. The theory of \cite{fps} is for short range interactions, and our purpose here is to see what happens at the edge of the facet, when the repulsion is there.

We denote by $\gamma$ the stiffness of the steps, and by $\tau=kT$ the temperature. We consider $N$ steps $x_1(y)>\ldots>x_N(y)$, with $x$ pointing towards the facet, with the above repulsion, and with a quadratic potential. This model is exactly solvable, and at the edge we obtain:

\begin{main}
The steps in a quadratic potential form a stationary Dyson Brownian motion, with
$$\beta=1+\sqrt{1+\frac{4\gamma A}{\tau^2}}$$
and for $N\to\infty$, the first steps are as $x_e+a\Lambda_i(y/b)$, where $\Lambda_1>\Lambda_2>\ldots$ is the Airy line ensemble of parameter $\beta$, $x_e$ is the edge of the limiting shape, and
$$a^3=\frac{\beta^2\tau^2}{8\gamma F}\quad,\quad b=\frac{4\gamma a^2}{\beta\tau}$$
with $F$ being the force on the steps, at the edge. For a facet whose edge has curvature $\kappa$ we have $F=\gamma\kappa$, and so the fluctuations of the edge are of order $\kappa^{-1/3}$, for any repulsion.
\end{main}

Here the Airy line ensemble of parameter $\beta$ is the limit at the edge of the Dyson Brownian motion, constructed by Landon \cite{lan}, Gorin, Xu and Zhang \cite{gxz} and Huang and Zhang \cite{hzh}. That the first step has the law of Tracy and Widom with parameter $\beta$ is known in the physics of cold atoms \cite{kld}, \cite{ste}, where the same model appears. What interests us here is what this limit object knows about the crystal. For $\beta=2$ it is the one of Pr\"ahofer and Spohn \cite{psp}, and a basic tool for studying it is the Brownian Gibbs property of Corwin and Hammond \cite{cha}: if we erase a piece of a curve $\Lambda_i(t)-t^2$, then given the rest, this piece is a Brownian bridge, conditioned not to touch the other curves. This is no longer true for $\beta\neq2$, as noted in \cite{hzh}, and it was not known how to extend this approach to other values of $\beta$, see \cite{gxz}. But the crystal tells us what the correct statement is, namely that the curves repel each other exactly as the steps do:

\begin{main}
For $\beta\geq2$, given the curves $\Lambda_j$ with $j>k$, and the curves $\Lambda_1,\ldots,\Lambda_k$ outside an interval, the curves inside it are Brownian bridges of variance $4/\beta$, reweighted by
$$\exp\left(-\int\frac{\beta}{2}\sum_{l\leq k}\Lambda_l+(\beta-2)\sum_{l\leq k,\,l<j}\frac{1}{(\Lambda_l-\Lambda_j)^2}\right)$$
and conditioned not to cross, and in the infinite sum everything converges.
\end{main}

The first term is the uniform force, which disappears when passing to the curves $\Lambda_i(t)-t^2$, and is doubled for $\Lambda_i(t)+t^2$, which are the steps in the coordinates of the crystal. The second term is the repulsion. Is the crystal in equilibrium in a unique way? For $\beta=2$ the uniqueness was proved by Aggarwal and Huang \cite{ahu}, and this is a difficult result. With repulsion the energy is convex, in a strict sense, and this leads to a much simpler proof, where we compare 2 solutions as if the steps were connected by springs:

\begin{main}
For $\beta>2$, the Airy line ensemble is the unique family of curves having the above Gibbs property, such that the $i$-th curve is close to the $i$-th zero of the Airy function, and the curves are not too close to each other. Thus any model with the same energy at the edge, and with this type of estimates, has the same limit.
\end{main}

The precise assumptions, which hold for the Airy line ensemble, will be explained in the text. The next results are about the forces. For lead the average force between the steps, far from the facets, was measured in \cite{nbe}. Here is what we obtain, first at the edge, and then far from it:

\begin{main}
For $\beta>2$ and any $i\geq1$ we have the formula
$$E\sum_{l\leq i<j}\frac{1}{(\Lambda_l-\Lambda_j)^3}=\frac{\beta i}{4(\beta-2)}$$
which says that the average repulsion on the first $i$ steps is exactly $i$ times the force $F$. As a consequence, at any temperature the average width of the $i$-th terrace is at least $(2A/iF)^{1/3}$.
\end{main}

Far from the facets the steps have a constant density, and their positions along a line are given by the process $Sine_\beta$ of Valk\'o and Vir\'ag \cite{vvi}. We obtain there the same factor $\beta/(\beta-2)$:

\begin{main}
For the points $\ldots<x_{-1}<x_0<x_1<\ldots$ of the process $Sine_\beta$, with density $1$, seen from a typical point, and for $\beta>2$, we have
$$E\sum_{i\leq0<j}\frac{1}{(x_j-x_i)^3}=\frac{\pi^2}{6}\cdot\frac{\beta}{\beta-2}$$
and this is the average force between the steps, far from the facets.
\end{main}

These results are based on the following estimate, which comes from a simple remark, saying that the density of the distance $r$ between 2 points is always $r^\beta$ times a log-concave function:

\begin{main}
For $\beta>2$ there are constants $K,K'>0$, depending only on $\beta$, such that the width $D_i$ of the $i$-th terrace at the edge satisfies, in units of $a$,
$$K'(i^{1/3}\varepsilon)^{\beta+1}\leq P(D_i\leq\varepsilon)\leq K(i^{1/3}\varepsilon)^{\beta+1}$$
for any $i\geq1$ and $0<\varepsilon\leq i^{-1/3}$. Since the average of $D_i$ is of order $i^{-1/3}$, the small terraces are equally rare everywhere.
\end{main}

We have as well some results on what happens along the steps. We will prove that the fourth derivative of the correlations of the positions gives the correlations of the forces, which is a kind of Newton law, and we will deduce from this a lower bound for the fluctuations of the steps. When $T\to0$ we have $\beta\to\infty$, and the steps are placed at the zeros of the Airy function. These zeros satisfy $\sum_{j\neq i}(a_i-a_j)^{-3}=1/4$, for any $i$, and this is the balance of forces. We will prove that this equilibrium is unique, and we will compute some of its deformations, and then the correlations along the steps, with the help of the Airy function itself.

Finally, the probability for the first step to go far inside the facet, at a distance $d$ from its average position, has the same leading term as for a step without repulsion, because the step which does this is alone. In the other direction the repulsion matters, and the leading term is divided by $\beta$.

For lead at 300 or 350 kelvins, the data in \cite{dsc} and \cite{nbe} give $\beta$ between $4$ and $7$, depending on which measurements we use. We compute the laws of the first points for such values of $\beta$, by using the differential equation of Bloemendal and Vir\'ag \cite{bvi}, and then, with simulations, the laws of the first terraces. The conclusion is that the repulsion is almost invisible when looking at the first step only, whose fluctuations grow by about 20\%, but it is very visible when looking at the first terrace, which becomes between $1.5$ and $2$ times wider, with a relative fluctuation of about 30\%, instead of 43\%. We do not know of any measurement of these terraces, and we hope that our computations can be useful for this.

The paper is organized as follows: in section 1 we discuss the steps and the facets of lead, in sections 2 and 3 we study the exactly solvable model, and its limit at the edge, in section 4 we prove the estimates on the small terraces, in sections 5 and 6 we discuss the balance of forces, at the edge and far from it, in sections 7 and 8 we prove the Gibbs property, and the uniqueness, in section 9 we study the forces along the steps, in section 10 we discuss the low temperatures, and in sections 11 and 12 we study the first terraces, and we go back to experiments, and to lead.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful reading of a first version of this paper, which corrected several mistakes, and for his proofs of several results, including the uniqueness for $2<\beta\leq3$, the lower bound for the probability of small terraces, and the correlations along the steps at low temperatures.

\section{Steps and facets of lead}

Lead forms a face-centered cubic crystal, whose points are at distance $3.50$ angstroms between first neighbors. The densest planes are those orthogonal to the diagonals of the cube, called of type (111), at distance $h=2.86$ angstroms from each other, and the biggest facets are of this type. The crystals in \cite{dsc}, \cite{nbe} are obtained by melting a thin film of lead on a surface of ruthenium, which gives drops with a diameter of about one micron, and then by cooling, and waiting. They have at the top a round facet of type (111), of radius 60 to 280 nanometers, surrounded by steps which are closed curves around it. A picture of the steps, seen from above, and of the profile of the crystal, is as follows:

\begin{center}
\begin{tikzpicture}[scale=.8]
\foreach \r in{2.338,4.088,5.521,6.787,7.944,9.023,10.04}\draw[magenta,thick](90-38:{5+.33*\r})arc(90-38:90+38:{5+.33*\r});
\node at(0,4.7){facet};
\draw[->](0,5.1)--(0,8.9);\node[right]at(0,8.95){\small away from the facet};
\begin{scope}[xshift=5.2cm,yshift=5cm]
\draw[magenta,thick](0,3)--(1.17,3)--(1.17,2.7)--(2.04,2.7)--(2.04,2.4)--(2.76,2.4)--(2.76,2.1)--(3.39,2.1)--(3.39,1.8)--(3.97,1.8)--(3.97,1.5)--(4.51,1.5)--(4.51,1.2)--(5.02,1.2)--(5.02,.9)--(5.5,.9)--(5.5,.6)--(5.95,.6)--(5.95,.3)--(6.39,.3);
\node[above]at(.5,3){facet};\draw[->](2.5,3.2)--(1.65,2.77);\node[right]at(2.45,3.3){\small first terrace};
\draw[dashed](.55,2.7)--(1.17,2.7);\draw[<->](.7,2.7)--(.7,3);\node[left]at(.7,2.8){\small$h$};
\draw[dashed](0,0)--(6.5,0);\node[below]at(3.2,0){\small distance from the center};
\end{scope}
\end{tikzpicture}
\end{center}

We describe the steps with 3 constants. The first one is the free energy $\varepsilon$ of a step, per unit of length, which depends on its direction $\theta$. The second one is the stiffness, given by:
$$\gamma=\varepsilon(\theta)+\varepsilon''(\theta)$$

This is what matters for the small oscillations, in the sense that a step which is almost parallel to an axis, and is given by a function $x(y)$, has energy $\gamma x'(y)^2/2$ per unit of length, up to constants. The third one is the constant $A$ of the repulsion $A/r^2$ between 2 parallel steps at distance $r$, per unit of length. This comes from the deformation of the crystal around each step, and is valid when $r$ is bigger than a few atomic distances. So for steps $x_1(y)>\ldots>x_N(y)$, in a potential $U$, the energy is:
$$\mathcal E=\int\left(\sum_i\frac{\gamma}{2}x_i'(y)^2+\sum_iU(x_i(y))+\sum_{i<j}\frac{A}{(x_i(y)-x_j(y))^2}\right)dy$$

At temperature $T$ the steps are random curves, with weights $e^{-\mathcal E/\tau}$, where $\tau=kT$, and where $k$ is the constant of Boltzmann. The first term gives a Brownian motion, for each step, whose variance per unit of length is:
$$\sigma^2=\frac{\tau}{\gamma}$$

The other terms give a density with respect to this Brownian motion. As explained in \cite{epi}, such curves are as the trajectories, in imaginary time, of quantum particles on a line, which repel each other as $1/r^2$, and do not cross. This is the system of Calogero and Sutherland, whose properties depend only on the following number, with no units:
$$\widetilde A=\frac{\gamma A}{\tau^2}$$

We will use instead of this the number $\beta\geq2$ given by $\beta(\beta-2)=4\widetilde A$. When the steps are parallel, with density $\rho$, the energy computed by Sutherland \cite{sut} gives for the free energy per unit of area
$$f=f_0+\varepsilon\rho+\frac{\pi^2\tau^2\beta^2}{24\gamma}\,\rho^3$$
and the coefficient of $\rho^3$ was measured for lead, from the shape of the crystals, in \cite{nbe}.

What is the force on the steps, near the edge of the facet? For a crystal with fixed volume there is a pressure, and we denote by $P$ this pressure times $h$, which pushes each step outwards, by making each layer bigger. By the theorem of Wulff, or by using that the divergence of the gradient of $f$ is constant, the shape of the facet is given by the function $\varepsilon$, as for a crystal in 2 dimensions, but with pressure $P/2$. We obtain:

\begin{proposition}
Let $\kappa$ be the curvature of the edge of the facet, at a smooth point, and let $\gamma$ be the stiffness of the steps there. Then the pressure is $P=2\gamma\kappa$. In coordinates moving with the edge, where the edge becomes a line, the steps are pushed away from the facet by a uniform force
$$F=\gamma\kappa$$
per unit of length, and this force is balanced by the repulsion of the other steps, and by their entropy.
\end{proposition}

\begin{proof}
Let $v$ be the slope of the surface, as a vector of length $h\rho$, and $x$ be the position in the plane, with respect to the center. At equilibrium the divergence of $\nabla f(v)$ is constant, and the theorem of Wulff says that $\nabla f(v)=(P/2h)x$, with the normalization coming from the fact that one more layer, of unit area, gives an energy $P$. At $v=0$ the function $f$ has a cone, given by $\varepsilon$, and so the facet is formed by the points $x$ satisfying $(P/2)\langle x,n\rangle\leq\varepsilon(n)$, for any unit vector $n$. Its boundary is the curve having $\varepsilon$ as support function, up to a factor $P/2$, and the radius of curvature of this curve is $(\varepsilon+\varepsilon'')/(P/2)=2\gamma/P$. Thus $P=2\gamma\kappa$.

Let us take the axis $y$ along the edge, and $x$ pointing towards the facet, which is the convex set $x\geq\kappa y^2/2$, near our point. The energy of a step is $\gamma x'^2/2+Px$, and with $x=\kappa y^2/2+u$ we have
$$\frac{\gamma}{2}(u'+\kappa y)^2+Pu=\frac{\gamma}{2}u'^2+(P-\gamma\kappa)u+\gamma\kappa(yu)'+c(y)$$
and the third term is a derivative, and the fourth one does not depend on the curve. We are left with a force $P-\gamma\kappa=\gamma\kappa$, and since the differences between steps do not change, the repulsion does not change either.
\end{proof}

Thus half of the pressure is used for keeping the step curved, and the other half is transmitted to the other steps. Here we have replaced the steps, which are closed curves, by curves which are almost parallel to a line, and this is reasonable because, as we will see, everything happens at distances of order $\kappa^{-1/3}$ from the edge, and of order $\kappa^{-2/3}$ along it, both much smaller than the radius $1/\kappa$.

\section{Steps in a quadratic potential}

For $N$ steps we need a potential which keeps them together, and we choose $U(x)=Cx^2/2$, because the model is then exactly solvable. What matters for us is the edge, where the potential is as good as linear, with the force being the derivative there. We denote by $c$ the positive number given by
$$c^2=\frac{C\gamma}{\tau^2}$$
and we consider the function of Calogero, on the domain $x_1>\ldots>x_N$:
$$\psi(x)=\prod_{i<j}(x_i-x_j)^{\beta/2}\exp\left(-\frac{c}{2}\sum_ix_i^2\right)$$

The following computation is well known, and is at the origin of everything:

\begin{proposition}
We have the formula
$$\frac{\Delta\psi}{\psi}=\beta\left(\frac{\beta}{2}-1\right)\sum_{i<j}\frac{1}{(x_i-x_j)^2}+c^2\sum_ix_i^2-cN-\frac{c\beta N(N-1)}{2}$$
valid at any point of our domain.
\end{proposition}

\begin{proof}
With $w=\log\psi$ we have $\Delta\psi/\psi=\sum_i(\partial_iw)^2+\Delta w$, and:
$$\partial_iw=\frac{\beta}{2}\sum_{j\neq i}\frac{1}{x_i-x_j}-cx_i$$

When taking squares and summing, the terms with 3 different points cancel, because of the identity $\frac{1}{(x-y)(x-z)}+\frac{1}{(y-x)(y-z)}+\frac{1}{(z-x)(z-y)}=0$. The mixed terms give $-c\beta\sum_{i\neq j}\frac{x_i}{x_i-x_j}=-c\beta N(N-1)/2$, and since we have $\Delta w=-\frac{\beta}{2}\sum_{i\neq j}\frac{1}{(x_i-x_j)^2}-cN$, this gives the result.
\end{proof}

We can now describe the steps. Let us recall that the Dyson Brownian motion, introduced by Dyson \cite{dys} for $\beta=1,2,4$, is given by equations of the following type, where $W_i$ are independent Brownian motions:
$$dx_i=\sigma dW_i+\sigma^2\left(\frac{\beta}{2}\sum_{j\neq i}\frac{1}{x_i-x_j}-cx_i\right)dy$$

By \cite{cle}, \cite{rsh}, for $\beta\geq1$ these equations have a unique solution, which exists for all times, and there are no collisions. The law with density proportional to $\psi^2$ is stationary, and this is the law of the eigenvalues of the Gaussian random matrices with parameter $\beta$:
$$\psi(x)^2=\prod_{i<j}(x_i-x_j)^\beta\exp\left(-c\sum_ix_i^2\right)$$

The point now is that our steps are given by these equations, with $\sigma^2=\tau/\gamma$ as in section 1, and with the parameter $\beta$ coming from the repulsion:

\begin{theorem}
Consider $N$ steps on $[-L,L]$, with energy $\mathcal E$, with $U(x)=Cx^2/2$, with fixed endpoints, and with probability weights $e^{-\mathcal E/\tau}$. For $L\to\infty$ these steps converge to the stationary Dyson Brownian motion, with the above constants $\sigma,c$, and with:
$$\beta=1+\sqrt{1+\frac{4\gamma A}{\tau^2}}$$
Moreover, this Dyson Brownian motion has the Gibbs property: inside any interval $[s,t]$, given its values outside, it is given by independent Brownian bridges of variance $\sigma^2$, conditioned not to cross, with weights $e^{-V/\tau}$, where $V$ is the integral over $[s,t]$ of the potential and of the repulsion.
\end{theorem}

\begin{proof}
We first prove the second assertion. Let $X$ be the Dyson Brownian motion, started at $x$ at the time $s$. By the theorem of Girsanov, applied up to the first time when 2 points are at distance $1/n$, and then with $n\to\infty$, which is possible since there are no collisions, the density of its law with respect to $N$ Brownian motions of variance $\sigma^2$ is
$$\exp\left(\int_s^t\nabla w\cdot dX-\frac{\sigma^2}{2}\int_s^t|\nabla w|^2dy\right)=\frac{\psi(X(t))}{\psi(X(s))}\exp\left(-\frac{\sigma^2}{2}\int_s^t\frac{\Delta\psi}{\psi}(X)dy\right)$$
on the event that the curves do not cross, and is $0$ elsewhere. Here we have used the It\^o formula for $w=\log\psi$. By Proposition 2.1, the last exponent is, up to an additive constant,
$$-\int_s^t\left(\frac{\sigma^2\beta}{2}\left(\frac{\beta}{2}-1\right)\sum_{i<j}\frac{1}{(X_i-X_j)^2}+\frac{\sigma^2c^2}{2}\sum_iX_i^2\right)dy$$
and this is $-V/\tau$ when $\sigma^2c^2/2=C/(2\tau)$, which is the definition of $c$, and when $\sigma^2\beta(\beta-2)/4=A/\tau$, which is the definition of $\beta$. The factors $\psi(X(s)),\psi(X(t))$ depend only on the endpoints, and so the second assertion is proved.

For the first assertion, let $K_l(x,x')$ be the average of $e^{-V/\tau}$ over the Brownian bridges from $x$ to $x'$, on an interval of length $l$, which do not cross, multiplied by the density at $x'$ of the Brownian motion started at $x$. This is the kernel of $e^{-lH}$, with $H=-\frac{\sigma^2}{2}\Delta+\frac{v}{\tau}$, where $v$ is the sum of the potential and of the repulsion, as a function of $x_1,\ldots,x_N$, and with Dirichlet conditions. Since $v$ goes to infinity, $H$ has discrete spectrum, and since $\psi$ is a positive eigenfunction, it is the unique ground state, with some eigenvalue $e$. Thus $e^{le}K_l(x,x')\to\psi(x)\psi(x')/\|\psi\|^2$ when $l\to\infty$. For the steps on $[-L,L]$ with endpoints $u,v$, the density of their values $x,x'$ at the points $-l,l$ is
$$\frac{K_{L-l}(u,x)K_{2l}(x,x')K_{L-l}(x',v)}{K_{2L}(u,v)}\to\frac{e^{2le}\psi(x)K_{2l}(x,x')\psi(x')}{\|\psi\|^2}$$
and the limit is the density of the values of the stationary Dyson Brownian motion at $-l,l$. Together with the Gibbs property on $[-l,l]$, this gives the result.
\end{proof}

When there is no repulsion we have $\beta=2$, and the steps are as the eigenvalues of Hermitian matrices. When the repulsion is attractive, with $-1\leq4\widetilde A<0$, the same formula gives numbers $1\leq\beta<2$, but there are then several possible boundary conditions, and we will not discuss this here. The cases $\beta=1,2,4$ come from matrices with real, complex and quaternionic entries, and for the other values of $\beta$ there are the tridiagonal matrices of Dumitriu and Edelman \cite{ded}, that we will use later.

Here is now a first balance of forces, which is exact for any finite number of steps:

\begin{theorem}
Assume $\beta>2$, and let $x_1>\ldots>x_N$ be random, with density proportional to $\psi^2$. Then for any $i<N$ we have
$$E\sum_{l\leq i<j}\frac{1}{(x_l-x_j)^3}=\frac{2c^2}{\beta(\beta-2)}\,E(x_1+\ldots+x_i)$$
with both sides being finite. For $\beta=2$ the left side is infinite.
\end{theorem}

\begin{proof}
Let $\partial=\partial_1+\ldots+\partial_i$. By Proposition 2.1, the function $\partial(\Delta\psi/\psi)$ is
$$-\beta(\beta-2)\sum_{l\leq i<j}\frac{1}{(x_l-x_j)^3}+2c^2(x_1+\ldots+x_i)$$
because the distances between the points $x_1,\ldots,x_i$ are not changed by $\partial$. Thus we must prove that this function has average $0$. We have:
$$\psi^2\,\partial\left(\frac{\Delta\psi}{\psi}\right)=\psi\Delta(\partial\psi)-(\partial\psi)\Delta\psi=div\left(\psi\nabla(\partial\psi)-(\partial\psi)\nabla\psi\right)=div\left(\psi^2\nabla(\partial\log\psi)\right)$$

By the formula in the proof of Proposition 2.1, the norm of $\nabla(\partial\log\psi)$ is at most $K+K\sum_{l\leq i<j}(x_l-x_j)^{-2}$. Let us integrate on the domain where the distances between consecutive points are bigger than $\delta$. On the part of the boundary where one of these distances is $\delta$, the function $\psi^2$ contains a factor $\delta^\beta$, and the factors $(x_l-x_j)^\beta$ for the other pairs. Thus the norm of our field is there at most $\delta^{\beta-2}$ times a polynomial, times a Gaussian function, even when several distances are small, and the flux goes to $0$ with $\delta$, as $\beta>2$. The integral of $\psi^2/r^3$, which is as that of $r^{\beta-3}$, converges, and this gives the result. Finally, for $\beta=2$ the integral of $r^{-1}$ diverges.
\end{proof}

For 2 steps, both sides can be computed with the gamma function. We have checked Proposition 2.1 for $N=2,3,4$, and Theorem 2.3 for $N=2$, and for $N=3$ and $\beta=4$, with the program {\tt model.py}.

\section{Random matrices at the edge}

Let $\lambda_1>\ldots>\lambda_N$ be random, with density proportional to $\prod_{i<j}(\lambda_i-\lambda_j)^\beta\exp(-\frac{\beta}{4}\sum_i\lambda_i^2)$. For $\beta=2$ these are the eigenvalues of a Hermitian matrix with Gaussian entries of variance 1. The density of these points is close to a semicircle on $[-2\sqrt N,2\sqrt N]$, and the biggest ones are at distance of order $N^{-1/6}$ from $2\sqrt N$. So let us set:
$$\Lambda_i^N=N^{1/6}(\lambda_i-2\sqrt N)$$

By a theorem of Ram\'irez, Rider and Vir\'ag \cite{rrv}, conjectured by Edelman and Sutton \cite{esu}, for $N\to\infty$ these points converge to random points $\Lambda_1>\Lambda_2>\ldots$, such that $-\Lambda_i$ are the eigenvalues of the random operator
$$-\frac{d^2}{dx^2}+x+\frac{2}{\sqrt\beta}\,B'(x)$$
on $[0,\infty)$, with Dirichlet condition at $0$, where $B'$ is a white noise. The law of $\Lambda_1$ is the law of Tracy and Widom with parameter $\beta$, that we denote $TW_\beta$. For $\beta=1,2,4$ this was found in \cite{tw1}, \cite{tw2}.

In order to have the whole curves, we consider the stationary solution of the equations
$$d\Lambda_i^N=\frac{2}{\sqrt\beta}\,dW_i+\left(\sum_{j\neq i}\frac{2}{\Lambda_i^N-\Lambda_j^N}-2N^{1/3}-N^{-1/3}\Lambda_i^N\right)dt$$
whose law at a fixed time is the above one. We will use the following result:

\begin{theorem}[\cite{gxz}, \cite{hzh}, \cite{lan}]
For $\beta\geq1$ and $N\to\infty$, for any $k$, the curves $\Lambda_1^N,\ldots,\Lambda_k^N$ converge in law, uniformly on the compact intervals, to random continuous curves $\Lambda_1\geq\ldots\geq\Lambda_k$. The infinite family $(\Lambda_i(t))$ obtained in this way is stationary, and is called Airy line ensemble of parameter $\beta$.
\end{theorem}

Our normalization is such that each curve has local variance $4/\beta$, and for $\beta=2$ the first curve is the usual Airy process of \cite{psp}. In \cite{gxz}, \cite{hzh} all the values $\beta>0$ are covered, and the time is normalized differently.

We can go back now to the steps. Let $x_e$ be the edge of the semicircle, and $F=Cx_e$ be the derivative of the potential there. We have then:

\begin{theorem}
The steps in a quadratic potential are given by $x_i(y)=x_e+a\Lambda_i^N(y/b)$, with
$$a^3=\frac{\beta^2\tau\sigma^2}{8F}\quad,\quad b=\frac{4a^2}{\beta\sigma^2}$$
for any $N$. Thus when $N\to\infty$ with $F$ being fixed, the first steps, with respect to the edge, converge to $a\Lambda_i(y/b)$.
\end{theorem}

\begin{proof}
The change of variables $x=s\lambda$ transforms $\exp(-c\sum x_i^2)$ into $\exp(-\frac{\beta}{4}\sum\lambda_i^2)$ when $s=\sqrt{\beta/4c}$. Thus we have $x_e=2s\sqrt N=\sqrt{\beta N/c}$, and the points are $x_e+a\Lambda_i^N$, with $a=sN^{-1/6}$. By definition of $c$ we have $C=\tau\sigma^2c^2$, and so $F=\tau\sigma^2c^{3/2}(\beta N)^{1/2}$, and this gives:
$$\frac{\beta^2\tau\sigma^2}{8F}=\frac{\beta^{3/2}}{8c^{3/2}N^{1/2}}=\left(\frac{\beta}{4c}\right)^{3/2}N^{-1/2}=a^3$$

Regarding the time, the curves $a\Lambda_i^N(y/b)$ have local variance $4a^2/(\beta b)$, and this equals $\sigma^2$ precisely when $b$ is as in the statement. Let us replace $\Lambda_i^N(y/b)=(x_i-x_e)/a$ in the equations for $\Lambda_i^N$, with $x_e=2aN^{2/3}$. In the drift of $x_i$ the coefficient of the sum of the numbers $1/(x_i-x_j)$ becomes $2a^2/b=\sigma^2\beta/2$, and what is left is $-N^{-1/3}x_i/b=-\sigma^2cx_i$. Thus we obtain the equations for $x_i$ in section 2. The last assertion follows from Theorem 3.1.
\end{proof}

With $\sigma^2=\tau/\gamma$ we obtain the formulas in Theorem A. By Proposition 1.1, for the edge of a facet we have $F=\gamma\kappa$, and so our formulas become:
$$a^3=\frac{\beta^2\sigma^4}{8\kappa}\quad,\quad b=\frac{4a^2}{\beta\sigma^2}\quad,\quad\kappa=\frac{2a}{b^2}$$

The last formula means that, in the coordinates of the crystal, where the edge of the facet is a parabola, the steps are the curves $a(\Lambda_i(t)+t^2)$, with $t=y/b$. This is not the usual parabola: for $\beta=2$ the curves having the Brownian Gibbs property in \cite{cha} are $\Lambda_i(t)-t^2$. We will explain this difference in section 7, where we will see that the force vanishes for one parabola, and is doubled for the other one.

Here is a comparison of steps without repulsion, at left, and with $\beta=6$, at right. These are simulations with $N=64$ curves, with the program {\tt paths.cpp}, where we draw the first 4 curves, and where the random numbers are the same in the 2 pictures:

\begin{center}
\begin{tikzpicture}[xscale=2.1,yscale=.72]
\draw[dashed](0,-.9)--(3,-.9);\node[above]at(1.5,-.9){\small facet, $\beta=2$};
\draw[magenta,thick]plot coordinates{(0,-2.97)(.06,-2.57)(.12,-2.38)(.18,-2.74)(.24,-2.67)(.30,-2.88)(.36,-3.33)(.42,-3.65)(.48,-3.46)(.54,-3.67)(.60,-3.71)(.66,-3.58)(.72,-3.27)(.78,-3.41)(.84,-3.28)(.90,-3.41)(.96,-3.69)(1.02,-3.53)(1.08,-3.57)(1.14,-4.08)(1.20,-3.93)(1.26,-4.38)(1.32,-3.73)(1.38,-4.16)(1.44,-4.06)(1.50,-3.79)(1.56,-3.56)(1.62,-4.03)(1.68,-3.95)(1.74,-3.81)(1.80,-3.40)(1.86,-3.50)(1.92,-3.86)(1.98,-3.52)(2.04,-3.38)(2.10,-3.22)(2.16,-3.19)(2.22,-3.08)(2.28,-2.57)(2.34,-2.65)(2.40,-2.72)(2.46,-2.90)(2.52,-3.12)(2.58,-2.40)(2.64,-2.23)(2.70,-2.07)(2.76,-1.97)(2.82,-2.23)(2.88,-2.41)(2.94,-1.88)(3.00,-2.46)};
\draw[blue,thick]plot coordinates{(0,-4.42)(.06,-4.44)(.12,-4.49)(.18,-4.02)(.24,-4.41)(.30,-4.46)(.36,-4.37)(.42,-4.33)(.48,-4.75)(.54,-4.26)(.60,-4.24)(.66,-4.54)(.72,-4.69)(.78,-4.74)(.84,-5.18)(.90,-5.36)(.96,-5.70)(1.02,-5.88)(1.08,-5.44)(1.14,-5.03)(1.20,-4.75)(1.26,-4.97)(1.32,-4.80)(1.38,-5.19)(1.44,-4.95)(1.50,-4.47)(1.56,-5.08)(1.62,-5.51)(1.68,-5.24)(1.74,-5.64)(1.80,-5.63)(1.86,-4.67)(1.92,-4.70)(1.98,-5.34)(2.04,-4.89)(2.10,-4.84)(2.16,-4.44)(2.22,-4.05)(2.28,-4.10)(2.34,-4.32)(2.40,-3.86)(2.46,-4.08)(2.52,-4.29)(2.58,-4.27)(2.64,-4.08)(2.70,-4.49)(2.76,-4.75)(2.82,-4.24)(2.88,-4.55)(2.94,-3.91)(3.00,-3.79)};
\draw[blue,thick]plot coordinates{(0,-5.93)(.06,-6.68)(.12,-6.59)(.18,-6.79)(.24,-6.76)(.30,-6.54)(.36,-6.42)(.42,-6.52)(.48,-6.57)(.54,-5.99)(.60,-5.97)(.66,-6.02)(.72,-6.20)(.78,-6.02)(.84,-5.84)(.90,-6.07)(.96,-6.72)(1.02,-6.76)(1.08,-6.75)(1.14,-6.83)(1.20,-6.54)(1.26,-6.62)(1.32,-5.76)(1.38,-6.02)(1.44,-6.15)(1.50,-6.38)(1.56,-6.72)(1.62,-6.95)(1.68,-6.50)(1.74,-6.88)(1.80,-6.20)(1.86,-5.95)(1.92,-5.84)(1.98,-5.91)(2.04,-5.86)(2.10,-5.67)(2.16,-6.12)(2.22,-5.84)(2.28,-5.83)(2.34,-5.54)(2.40,-5.63)(2.46,-5.39)(2.52,-5.63)(2.58,-5.65)(2.64,-6.05)(2.70,-5.88)(2.76,-5.94)(2.82,-5.78)(2.88,-5.25)(2.94,-5.08)(3.00,-5.32)};
\draw[blue,thick]plot coordinates{(0,-6.96)(.06,-7.55)(.12,-7.47)(.18,-7.93)(.24,-7.67)(.30,-7.26)(.36,-7.16)(.42,-7.64)(.48,-7.27)(.54,-7.19)(.60,-7.09)(.66,-7.27)(.72,-7.85)(.78,-7.24)(.84,-7.24)(.90,-7.42)(.96,-7.63)(1.02,-7.24)(1.08,-7.35)(1.14,-7.84)(1.20,-8.13)(1.26,-7.81)(1.32,-7.58)(1.38,-7.53)(1.44,-7.86)(1.50,-7.77)(1.56,-7.68)(1.62,-7.43)(1.68,-6.84)(1.74,-7.21)(1.80,-7.65)(1.86,-7.53)(1.92,-7.23)(1.98,-7.17)(2.04,-6.92)(2.10,-7.29)(2.16,-7.55)(2.22,-6.89)(2.28,-7.29)(2.34,-7.14)(2.40,-6.61)(2.46,-6.80)(2.52,-6.51)(2.58,-7.14)(2.64,-6.53)(2.70,-6.81)(2.76,-6.89)(2.82,-6.68)(2.88,-6.47)(2.94,-6.41)(3.00,-6.38)};
\draw[dashed](3.6,-.9)--(6.6,-.9);\node[above]at(5.1,-.9){\small facet, $\beta=6$};
\draw[magenta,thick]plot coordinates{(3.60,-2.82)(3.66,-2.58)(3.72,-2.46)(3.78,-2.66)(3.84,-2.61)(3.90,-2.72)(3.96,-2.98)(4.02,-3.17)(4.08,-3.06)(4.14,-3.18)(4.20,-3.23)(4.26,-3.15)(4.32,-2.97)(4.38,-3.04)(4.44,-2.96)(4.50,-3.02)(4.56,-3.18)(4.62,-3.08)(4.68,-3.10)(4.74,-3.40)(4.80,-3.31)(4.86,-3.60)(4.92,-3.24)(4.98,-3.48)(5.04,-3.42)(5.10,-3.26)(5.16,-3.13)(5.22,-3.39)(5.28,-3.34)(5.34,-3.25)(5.40,-3.02)(5.46,-3.07)(5.52,-3.28)(5.58,-3.09)(5.64,-3.01)(5.70,-2.91)(5.76,-2.89)(5.82,-2.83)(5.88,-2.54)(5.94,-2.58)(6.00,-2.61)(6.06,-2.72)(6.12,-2.84)(6.18,-2.43)(6.24,-2.32)(6.30,-2.23)(6.36,-2.17)(6.42,-2.32)(6.48,-2.42)(6.54,-2.11)(6.60,-2.44)};
\draw[blue,thick]plot coordinates{(3.60,-4.26)(3.66,-4.27)(3.72,-4.31)(3.78,-4.05)(3.84,-4.28)(3.90,-4.32)(3.96,-4.27)(4.02,-4.23)(4.08,-4.47)(4.14,-4.18)(4.20,-4.15)(4.26,-4.32)(4.32,-4.42)(4.38,-4.46)(4.44,-4.71)(4.50,-4.83)(4.56,-5.04)(4.62,-5.15)(4.68,-4.91)(4.74,-4.67)(4.80,-4.50)(4.86,-4.59)(4.92,-4.48)(4.98,-4.72)(5.04,-4.59)(5.10,-4.31)(5.16,-4.66)(5.22,-4.92)(5.28,-4.77)(5.34,-5.01)(5.40,-5.04)(5.46,-4.54)(5.52,-4.54)(5.58,-4.90)(5.64,-4.64)(5.70,-4.60)(5.76,-4.37)(5.82,-4.13)(5.88,-4.15)(5.94,-4.28)(6.00,-4.00)(6.06,-4.12)(6.12,-4.24)(6.18,-4.22)(6.24,-4.11)(6.30,-4.35)(6.36,-4.50)(6.42,-4.21)(6.48,-4.39)(6.54,-4.03)(6.60,-3.95)};
\draw[blue,thick]plot coordinates{(3.60,-5.78)(3.66,-6.22)(3.72,-6.18)(3.78,-6.29)(3.84,-6.27)(3.90,-6.16)(3.96,-6.10)(4.02,-6.15)(4.08,-6.18)(4.14,-5.86)(4.20,-5.84)(4.26,-5.86)(4.32,-5.96)(4.38,-5.85)(4.44,-5.75)(4.50,-5.86)(4.56,-6.24)(4.62,-6.28)(4.68,-6.27)(4.74,-6.32)(4.80,-6.15)(4.86,-6.19)(4.92,-5.69)(4.98,-5.83)(5.04,-5.90)(5.10,-6.04)(5.16,-6.24)(5.22,-6.42)(5.28,-6.28)(5.34,-6.51)(5.40,-6.06)(5.46,-5.84)(5.52,-5.77)(5.58,-5.80)(5.64,-5.76)(5.70,-5.65)(5.76,-5.91)(5.82,-5.75)(5.88,-5.75)(5.94,-5.58)(6.00,-5.63)(6.06,-5.49)(6.12,-5.63)(6.18,-5.65)(6.24,-5.91)(6.30,-5.81)(6.36,-5.84)(6.42,-5.74)(6.48,-5.43)(6.54,-5.32)(6.60,-5.46)};
\draw[blue,thick]plot coordinates{(3.60,-6.96)(3.66,-7.29)(3.72,-7.23)(3.78,-7.50)(3.84,-7.34)(3.90,-7.09)(3.96,-7.03)(4.02,-7.31)(4.08,-7.10)(4.14,-7.04)(4.20,-6.99)(4.26,-7.10)(4.32,-7.47)(4.38,-7.12)(4.44,-7.11)(4.50,-7.21)(4.56,-7.34)(4.62,-7.09)(4.68,-7.15)(4.74,-7.43)(4.80,-7.61)(4.86,-7.43)(4.92,-7.30)(4.98,-7.27)(5.04,-7.46)(5.10,-7.43)(5.16,-7.39)(5.22,-7.22)(5.28,-6.76)(5.34,-6.96)(5.40,-7.26)(5.46,-7.23)(5.52,-7.08)(5.58,-7.05)(5.64,-6.90)(5.70,-7.12)(5.76,-7.29)(5.82,-6.93)(5.88,-7.15)(5.94,-7.07)(6.00,-6.76)(6.06,-6.86)(6.12,-6.69)(6.18,-7.05)(6.24,-6.67)(6.30,-6.84)(6.36,-6.91)(6.42,-6.81)(6.48,-6.67)(6.54,-6.63)(6.60,-6.62)};
\end{tikzpicture}
\end{center}

With repulsion the steps are more regular, and each step follows its neighbors. We can also see here that the first step is almost the same in both pictures.

The macroscopic shape contains the same information. Near the edge, at distance $x$ which is big with respect to $a$, but small with respect to the crystal, the density of steps is of the form $B\sqrt x$, and the height is $z=z_0-\frac{2}{3}hBx^{3/2}$, which is the law of Pokrovsky and Talapov. We have:

\begin{theorem}
In the above model, the length $a$ is determined by the shape of the crystal, via
$$a=(\pi B)^{-2/3}$$
for any repulsion, and the curvature of the facet and the shape of the crystal are related by:
$$\kappa=\frac{\pi^2\beta^2\sigma^4B^2}{8}$$
Thus the variance of the first step is $(\pi B)^{-4/3}$ times the variance of $TW_\beta$, and the number $\beta$ can be found from the macroscopic shape, via the formula $\beta=\sqrt{8\kappa}/(\pi\sigma^2B)$.
\end{theorem}

\begin{proof}
The semicircle law has density $\frac{1}{2\pi}\sqrt{4N-\lambda^2}$, and at distance $u$ from the edge $2\sqrt N$ this is about $\frac{1}{\pi}N^{1/4}\sqrt u$. In terms of $x=aN^{1/6}u$, the density becomes $\frac{1}{\pi}a^{-3/2}\sqrt x$, and so $B=\frac{1}{\pi}a^{-3/2}$, which is the first formula. By taking $a^3=\beta^2\sigma^4/(8\kappa)$ we obtain the second formula, and the other assertions follow.
\end{proof}

For $\beta=2$ this is the formula $\kappa=\pi^2\sigma^4B^2/2$ from \cite{fps}, which comes from the universal jump of the Gaussian curvature at the edge of a facet, found by Akutsu, Akutsu and Yamamoto \cite{aay} for short range interactions. With the repulsion $A/r^2$ this jump depends on $\beta$, as explained in \cite{aky}, and measures it.

Let us also record the formula with no temperature in it. When $T\to0$ we have $\beta\tau\to2\sqrt{\gamma A}$, and so $a^3\to A/(2F)$. In general, since $\beta(\beta-2)=4\gamma A/\tau^2$, we have:
$$a^3=\frac{\beta}{\beta-2}\cdot\frac{A}{2F}$$

The factor $\beta/(\beta-2)$ has a simple meaning: this is the coefficient of $\rho^3$ in the free energy, divided by its value at $T=0$, which is $\pi^2A/6$. We will meet it again in sections 5 and 6.

\section{Repulsion and log-concavity}

In order to pass to the limit in the formulas of section 2, we must control the steps which are close to each other, uniformly in $N$. For this purpose we will use the following simple remark. In the density of $\lambda_1>\ldots>\lambda_N$, let us separate the factor coming from 2 given points:
$$\prod_{i<j}(\lambda_i-\lambda_j)^\beta\exp\left(-\frac{\beta}{4}\sum_i\lambda_i^2\right)=(\lambda_l-\lambda_j)^\beta\times\varphi(\lambda)$$

The function $\varphi$ is log-concave on the convex set $\lambda_1>\ldots>\lambda_N$, and by the theorem of Pr\'ekopa \cite{pre}, saying that the marginals of log-concave functions are log-concave, the density of the distance $r=\lambda_l-\lambda_j$ is of the form $r^\beta q(r)$, with $q$ log-concave. This gives a strong control on the small distances:

\begin{proposition}
Let $r>0$ be a random variable with average $m$, whose density is $r^\beta q(r)$, with $\beta>0$, and with $q$ log-concave. Then for any $\varepsilon>0$ and any $0<s<\beta+1$ we have:
$$P(r\leq\varepsilon)\leq e\left(1+\frac{m}{(\beta+1)\varepsilon}\right)^{-\beta-1}\quad,\quad E(r^{-s})\leq\frac{(\beta+1)^s\Gamma(\beta+1-s)}{\Gamma(\beta+1)}\cdot m^{-s}$$
Thus the probability of $r\leq\varepsilon$ is at most $K(\varepsilon/m)^{\beta+1}$, with $K$ depending only on $\beta$.
\end{proposition}

\begin{proof}
Let $g$ be a gamma variable with the same average, whose density is proportional to $r^\beta e^{-(\beta+1)r/m}$. The quotient of the densities of $r$ and $g$ is proportional to $q(r)e^{(\beta+1)r/m}$, and is log-concave. Thus it is bigger than $1$ on an interval, and smaller than $1$ outside it. Since the 2 densities have the same integral and the same average, this interval has 2 endpoints $0<u<v<\infty$, unless the laws are equal. Now let $\varphi$ be a convex function, and let $l$ be the affine function which equals $\varphi$ at $u$ and $v$. We have $\varphi-l\leq0$ on $[u,v]$, and $\varphi-l\geq0$ outside, and so:
$$E(\varphi(r))-E(\varphi(g))=E((\varphi-l)(r))-E((\varphi-l)(g))\leq0$$

This argument is well known, see \cite{whi}. With $\varphi(r)=r^{-s}$ we obtain the second estimate. With $\varphi(r)=e^{-r/\varepsilon}$, and by using $P(r\leq\varepsilon)\leq eE(e^{-r/\varepsilon})$, we obtain the first one.
\end{proof}

What is left is to have a lower bound for the average distances, and here we can use the exact formula in section 2. In the present units, for the points $\Lambda_i^N$, we have $c=\beta N^{-1/3}/4$, with the points being centered at $-2N^{2/3}$, and Theorem 2.3 becomes:
$$E\sum_{l\leq i<j}\frac{1}{(\Lambda_l^N-\Lambda_j^N)^3}=\frac{\beta}{4(\beta-2)}\left(i+\frac{E(\Lambda_1^N+\ldots+\Lambda_i^N)}{2N^{2/3}}\right)$$

We obtain in this way the following result, which is uniform in $N$, and uniform along the steps:

\begin{theorem}
Let $\beta>2$. There is a constant $K$, depending only on $\beta$, such that
$$P(\Lambda_i-\Lambda_{i+1}\leq\varepsilon)\leq K(i^{1/3}\varepsilon)^{\beta+1}$$
for any $i\geq1$ and $\varepsilon>0$. Also, for $0<s<\beta+1$ and any $i<j$ we have
$$E\left[(\Lambda_i-\Lambda_j)^{-s}\right]\leq K_s(j^{2/3}-i^{2/3})^{-s}$$
with $K_s$ depending only on $\beta,s$. The same estimates hold for $\Lambda_i^N$, uniformly in $N$.
\end{theorem}

\begin{proof}
By \cite{ded} the numbers $\lambda_i$ are the eigenvalues of a symmetric tridiagonal matrix $H_\beta$, with independent entries, the diagonal ones being Gaussian of variance $2/\beta$, and the other ones being $H_{k,k+1}=\chi_{\beta(N-k)}/\sqrt\beta$. Since $\lambda_1$ is at most the maximum over $k$ of the sums $|H_{k,k-1}|+|H_{kk}|+|H_{k,k+1}|$, we have $E(\lambda_1)\leq K\sqrt N$. Thus in the above formula the right side is at most $Ki$, and with $D=\Lambda_i^N-\Lambda_{i+1}^N$ we obtain $E(D^{-3})\leq Ki$. By Jensen we have then
$$E(\Lambda_i^N-\Lambda_{i+1}^N)\geq E(D^{-3})^{-1/3}\geq K'i^{-1/3}$$
and by summing, $E(\Lambda_i^N-\Lambda_j^N)\geq K''(j^{2/3}-i^{2/3})$. By the above discussion the density of this distance is $r^\beta q(r)$, with $q$ log-concave, and Proposition 4.1 gives the estimates for $\Lambda_i^N$. With $N\to\infty$ we obtain the estimates for $\Lambda_i$.
\end{proof}

For $\beta=2$ the exponent $\beta+1=3$ is the one of the determinantal processes. For finite $N$, a similar estimate, with a small loss in the exponent, and with a factor $N^\varepsilon$, was proved by Landon \cite{lan}. We will see in the next section that the exponent $\beta+1$ is optimal, and that the average width of the $i$-th terrace is of order $i^{-1/3}$. Thus the above result says that the small terraces are equally rare everywhere.

We will need as well the fact that the curves do not touch each other, when the time varies. We denote by $D_i^N=\Lambda_i^N-\Lambda_{i+1}^N$ the width of the $i$-th terrace.

\begin{theorem}
Let $\beta>2$. There is a constant $K$, depending only on $\beta$, such that
$$P\left(\min_{0\leq t\leq1}D_i^N(t)\leq\delta\right)\leq Ki^{(\beta+1)/3}\delta^{\beta-1}$$
for any $\delta\leq1$ and $i<N$. In particular, the curves $\Lambda_i$ do not touch each other.
\end{theorem}

\begin{proof}
By subtracting the equations for $\Lambda_i^N$ and $\Lambda_{i+1}^N$, with $D=D_i^N$ we have
$$dD=\sqrt\frac{8}{\beta}\,dW+\left(\frac{4}{D}-G\right)dt$$
with $G\geq0$. Indeed, $G$ contains the term $N^{-1/3}D$, and for any other curve $\Lambda_j^N$ the term $\frac{2}{\Lambda_{i+1}^N-\Lambda_j^N}-\frac{2}{\Lambda_i^N-\Lambda_j^N}$, which is positive, both for $j<i$ and for $j>i+1$. Physically, the other steps push the 2 steps together. Let $S$ be the first time in $[0,1]$ where $D\leq\delta$. After this time, $D$ is smaller than the solution $D'$ of the same equation with $G=0$, and with $D'(S)=\delta$, driven by the same $W$. This is a Bessel process, and by scaling, the probability to have $D'\leq2\delta$ during a time $\delta^2$ is a constant $q>0$, depending only on $\beta$. Thus the average time spent by $D$ below $2\delta$, in the interval $[0,2]$, is at least $q\delta^2P(S\leq1)$. By stationarity this average time is $2P(D(0)\leq2\delta)$, and we obtain
$$P\left(\min_{0\leq t\leq1}D(t)\leq\delta\right)\leq\frac{2}{q\delta^2}\,P(D(0)\leq2\delta)$$
so that Theorem 4.2 gives the estimate. By Theorem 3.1 the same estimate holds in the limit, and with $\delta\to0$ we obtain the last assertion, by using $\beta>1$.
\end{proof}

When $\beta=2$ the curves do not touch each other either, and this is known from \cite{cha}.

\section{The balance of forces}

We can now pass to the limit in the balance of forces. The force on the first $i$ steps is the same for each of them, and it must be balanced, on average, by the repulsion of the other steps:

\begin{theorem}
For $\beta>2$ and any $i\geq1$ we have
$$E\sum_{l\leq i<j}\frac{1}{(\Lambda_l-\Lambda_j)^3}=\frac{\beta i}{4(\beta-2)}$$
for the Airy line ensemble of parameter $\beta$, at any fixed time.
\end{theorem}

\begin{proof}
We use the formula for finite $N$, before Theorem 4.2. The numbers $\Lambda_l^N$ have log-concave laws, which converge, and so their averages converge too, and the right side goes to the one in the statement. Regarding the left side, for fixed $l,j$ the variables $(\Lambda_l^N-\Lambda_j^N)^{-3}$ converge in law to $(\Lambda_l-\Lambda_j)^{-3}$, and are bounded in $L^p$ for some $p>1$, by Theorem 4.2 with $3<s<\beta+1$. Thus their averages converge. Finally, by the same theorem these averages are at most $K(j^{2/3}-l^{2/3})^{-3}$, and the sum of these numbers over $l\leq i<j$ is finite. Thus we can exchange the sum and the limit.
\end{proof}

When $\beta\to2$ the right side goes to infinity, and indeed for $\beta=2$ the expectation is infinite. We have checked the formula with simulations, with the program {\tt terraces.py}, for $i=1,2,3$. The results, divided by $i$, are as follows, with an error of about 1\%, coming from the finite number of samples, and from the fact that the steps after the first 12 are replaced by their average positions:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
$\beta$ & exact & $i=1$ & $i=2$ & $i=3$\\
\hline
6 & 0.375 & 0.370 & 0.372 & 0.373\\
\hline
8 & 0.333 & 0.329 & 0.332 & 0.329\\
\hline
12 & 0.300 & 0.300 & 0.296 & 0.300\\
\hline
\end{tabular}
\end{center}

In the units of the crystal, the force between 2 steps at distance $r$ is $2A/r^3$, and by Theorem 3.2, and by the formula $a^3=\frac{\beta}{\beta-2}\cdot\frac{A}{2F}$, the above theorem says that:
$$E\sum_{l\leq i<j}\frac{2A}{(x_l-x_j)^3}=iF$$

Thus on average the repulsion balances exactly the force, and there is no term coming from the entropy. This looks surprising, since when $A=0$ there is no repulsion at all, and the force must be balanced by the entropy only. The explanation is that the entropy acts when the steps meet, and when $\beta>2$ this is too rare to give a contribution to the average force. In the limit $A\to0$ the average of $2A/r^3$ comes from very small distances, and gives the entropic force.

Here is now what this says about the terraces:

\begin{theorem}
For $\beta>2$ and any $i\geq1$, the average width of the $i$-th terrace satisfies:
$$E(\Lambda_i-\Lambda_{i+1})>\left(\frac{4(\beta-2)}{\beta i}\right)^{1/3}$$
In the units of the crystal, the average width of the $i$-th terrace is bigger than
$$\left(\frac{2A}{iF}\right)^{1/3}$$
which does not depend on the temperature.
\end{theorem}

\begin{proof}
By Theorem 5.1, with $D=\Lambda_i-\Lambda_{i+1}$, the average of $D^{-3}$ is strictly smaller than $\frac{\beta i}{4(\beta-2)}$, since there are other terms in the sum. By the inequality of Jensen we have $E(D)\geq E(D^{-3})^{-1/3}$, and this gives the first estimate. In the units of the crystal we have to multiply by $a$, and since $a^3\cdot\frac{4(\beta-2)}{\beta i}=\frac{2A}{iF}$, this gives the second one.
\end{proof}

Here the temperature disappears when $A$ and $F$ are fixed. In a real crystal $F=\gamma\kappa$ can change a bit with the temperature, because of the stiffness.

The number $(2A/iF)^{1/3}$ has a simple interpretation: this is the width of the $i$-th terrace at $T=0$, if only the neighboring steps would repel each other. Indeed, each terrace would have then to support the force $iF$ of the steps before it. So at any temperature the terraces are wider than in this simple model, and for the first terrace the picture is as follows, with the curve being the average width, in units of $a$, computed in section 11, and with the dashed curve being the bound:

\begin{center}
\begin{tikzpicture}[xscale=1.05,yscale=2]
\draw[->](2,0)--(10.5,0)node[right]{$\beta$};\draw[->](2,0)--(2,2.2);
\foreach \x in{2,4,6,8,10}{\draw(\x,.03)--(\x,-.03)node[below]{\small$\x$};}
\foreach \y in{1,2}{\draw(2.06,\y)--(1.94,\y)node[left]{\small$\y$};}
\draw[magenta,thick]plot[smooth]coordinates{(2,1.904)(2.5,1.873)(3,1.853)(4,1.827)(5,1.811)(6,1.801)(8,1.788)(10,1.780)};
\draw[blue,thick,dashed]plot[smooth]coordinates{(2,0)(2.01,.271)(2.03,.390)(2.06,.488)(2.1,.575)(2.2,.714)(2.3,.805)(2.5,.928)(2.75,1.029)(3,1.101)(3.5,1.197)(4,1.260)(5,1.339)(6,1.387)(8,1.442)(10,1.474)};
\node[above]at(8.5,1.8){\small average width of the first terrace};
\node[below]at(8.5,1.42){\small lower bound};
\end{tikzpicture}
\end{center}

When $\beta\to\infty$ the limits are $1.750$ for the average width, and $4^{1/3}=1.587$ for the bound, as we will see in section 10.

We can now go back to the small terraces, and show that the estimates in section 4 are optimal, uniformly over the terraces:

\begin{theorem}
Let $\beta>2$. There are constants $K,K'>0$, depending only on $\beta$, such that
$$E(\Lambda_i-\Lambda_{i+1})\leq Ki^{-1/3}\quad,\quad P(\Lambda_i-\Lambda_{i+1}\leq\varepsilon)\geq K'(i^{1/3}\varepsilon)^{\beta+1}$$
for any $i\geq1$, and for any $0<\varepsilon\leq i^{-1/3}$ in the second formula.
\end{theorem}

\begin{proof}
Let $M=i^{1/3}E(\Lambda_i-\Lambda_{i+1})$. For $l\leq i<j\leq2i$ the average of $\Lambda_l-\Lambda_j$ is at least $i^{-1/3}M$, and also at least $K(j-l)i^{-1/3}$, by Theorem 5.2. There are at most $m$ such pairs with $j-l=m$, and by Theorem 5.1 and Proposition 4.1 we obtain
$$\frac{\beta i}{4(\beta-2)}\leq K\sum_{m\geq1}\frac{mi}{(M+m)^3}+K\sum_{l\leq i,\,j>2i}\frac{1}{(j^{2/3}-l^{2/3})^3}\leq\frac{K'i}{1+M}+K'$$
and so $M$ is bounded, for $i$ big. This is the first estimate, which is clear for the other values of $i$. For the second one, let us work with finite $N$, and fix all the points except for $\lambda_i,\lambda_{i+1}$, and the middle $c$ of these 2 points. The density of $r=\lambda_i-\lambda_{i+1}$ is then proportional to
$$r^\beta e^{-\beta r^2/8}\prod_{j\neq i,i+1}\left|(c-\lambda_j)^2-\frac{r^2}{4}\right|^\beta$$
on an interval starting at $0$, and is $r^\beta$ times a decreasing function. For such a density we have $P(r\leq u)\geq(u/v)^{\beta+1}P(r\leq v)$, for any $u\leq v$, by a change of variables. By taking averages, and then with $N\to\infty$, the same holds for $r=\Lambda_i-\Lambda_{i+1}$. With $v=2E(r)$ we have $P(r\leq v)\geq1/2$, and since $E(r)\leq Ki^{-1/3}$, this gives the result.
\end{proof}

With the program {\tt gaps.py} we find the following values of $i^{1/3}E(\Lambda_i-\Lambda_{i+1})$, with the numbers for $\beta=\infty$ coming from the zeros of the Airy function, as we will see in section 10:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\beta$ & $i=1$ & $i=2$ & $i=3$ & $i=4$ & $i\to\infty$\\
\hline
4 & 1.83 & 1.85 & 1.85 & 1.86 & 1.87\\
\hline
6 & 1.80 & 1.83 & 1.84 & 1.86 & 1.87\\
\hline
$\infty$ & 1.75 & 1.81 & 1.83 & 1.84 & 1.87\\
\hline
\end{tabular}
\end{center}

The last column is $(2\pi^2/3)^{1/3}$, which comes from the density $\frac{1}{\pi}\sqrt x$ of the steps, at distance $x$ from the edge. As for the small terraces, for $\beta=4$ the probability for the $i$-th terrace to be smaller than $i^{-1/3}/2$ is about $0.003$, for all the values $i=1,2,3,4$.

\section{Far from the facets}

Is there a similar balance of forces far from the facets, where the steps have a constant density? Here the model of Sutherland \cite{sut} is with $N$ points on a circle of length $L$, and with the function:
$$\psi(x)=\prod_{i<j}\left|\sin\frac{\pi(x_i-x_j)}{L}\right|^{\beta/2}$$

The density $\psi^2$ is the one of the circular ensembles of Dyson. We have, by \cite{sut}:
$$\frac{\Delta\psi}{\psi}=\beta\left(\frac{\beta}{2}-1\right)\sum_{i<j}\frac{\pi^2/L^2}{\sin^2(\pi(x_i-x_j)/L)}-\frac{\pi^2\beta^2N(N^2-1)}{12L^2}$$

The function $\pi^2/\sin^2(\pi x)$ is the sum of $1/(x+k)^2$ over the integers $k$, and so, on the line, this is the repulsion $1/r^2$ between the points $x_i$, repeated periodically, with period $L$. Let us number the points on the line as $\ldots<x_{-1}<x_0<x_1<\ldots$, with $x_{i+N}=x_i+L$, and with $L=N$, so that the density is $1$. Here $x_0$ is chosen uniformly among the $N$ points, and is then moved to the position $0$. We have then:

\begin{theorem}
For the circular ensemble with $N$ points, with $L=N$, we have
$$E\sum_{i\leq0<j}\frac{1}{(x_j-x_i)^3}=\frac{\pi^2}{6}\cdot\frac{\beta}{\beta-2}\left(1-\frac{1}{N^2}\right)\quad,\quad E\sum_{j>0}\frac{1}{(x_j-x_0)^2}=\frac{\pi^2}{6}\cdot\frac{\beta}{\beta-1}\left(1-\frac{1}{N^2}\right)$$
where at left $\beta>2$, and at right $\beta>1$, and where the pairs of points which are equal modulo $N$ are not counted.
\end{theorem}

\begin{proof}
Let $e=\pi^2N(N^2-1)/12$, and consider the operator $H=-\Delta+\frac{\beta(\beta-2)}{2}V$, with $V=\sum(x_j-x_i)^{-2}$, the sum being over the pairs of different points, and their images. Its ground state is $\psi$, with energy $E_0=\beta^2e/L^2$. By the formula of Feynman and Hellmann, the derivative of $E_0$ with respect to a parameter is the average of the derivative of $H$. We do this in 2 ways. First, with respect to $\beta$ we have, with $L=N$:
$$\frac{2\beta e}{N^2}=(\beta-1)E(V)$$

The average of $V$ is $N$ times the second sum in the statement, by symmetry, and this gives the second formula. Near a point where $r=x_{i+1}-x_i$ is small the functions $\psi,\frac{d\psi}{d\beta}$ are of order $r^{\beta/2},r^{\beta/2}\log r$, and so the terms at the boundary are $O(r^{\beta-1}\log r)$, and disappear for $\beta>1$. For the first formula we use the derivative with respect to $L$. Let us write $x_i=z_i+iL/N$, so that the numbers $z_i$ are periodic, and the operator $\Delta$ does not depend on $L$. Since the derivative of $(x_j-x_i)^{-2}$ is $-2\frac{j-i}{N}(x_j-x_i)^{-3}$, we obtain, at $L=N$:
$$-\frac{2\beta^2e}{N^3}=-\frac{\beta(\beta-2)}{N}\,E\sum\frac{j-i}{(x_j-x_i)^3}$$

Here the sum is over the same pairs as in $V$, with $i<j$. Each such pair is separated by exactly $j-i$ gaps, and so, by symmetry, the average of the sum is $N$ times the first sum in the statement. This gives the result. Observe that in the coordinates $z_i$ the domain depends on $L$. But near its boundary the functions $\psi,\frac{d\psi}{dL}$ are of order $r^{\beta/2},r^{\beta/2-1}$, and so the terms at the boundary are $O(r^{\beta-2})$, as in the proof of Theorem 2.3, and disappear for $\beta>2$.
\end{proof}

The second formula is the average energy in the model of Sutherland, see \cite{agl}. In the first formula all the gaps between consecutive points have the same weight. When choosing instead a point uniformly on the circle, independently of the others, and looking at the force through it, big gaps are preferred, and we obtain the second formula. So, there are 2 balances of forces, one for a typical terrace, with factor $\beta/(\beta-2)$, and one for a typical place on the surface, with factor $\beta/(\beta-1)$. When $N\to\infty$ we obtain the process $Sine_\beta$ of Valk\'o and Vir\'ag \cite{vvi}:

\begin{theorem}
Let $\ldots<x_{-1}<x_0<x_1<\ldots$ be the points of the process $Sine_\beta$, with density $1$, seen from a typical point $x_0$. Then we have
$$E\sum_{i\leq0<j}\frac{1}{(x_j-x_i)^3}=\frac{\pi^2}{6}\cdot\frac{\beta}{\beta-2}\quad,\quad E\sum_{j>0}\frac{1}{(x_j-x_0)^2}=\frac{\pi^2}{6}\cdot\frac{\beta}{\beta-1}$$
for $\beta>2$ and $\beta>1$ respectively. Also, $P(x_1-x_0\leq\varepsilon)\leq K\varepsilon^{\beta+1}$, with $K$ depending only on $\beta$.
\end{theorem}

\begin{proof}
The function $\log\sin$ is concave on $(0,\pi)$, and so in the coordinates $x_1<\ldots<x_N<x_1+N$ the density of the circular ensemble is log-concave, and remains so after removing one factor. Thus the density of $r=x_j-x_i$, with $0<j-i<N$, is $\sin(\pi r/N)^\beta$ times a log-concave function, and since $\log(\sin(\pi r/N)/r)$ is concave, it is of the form $r^\beta q(r)$ with $q$ log-concave. Since $E(r)=j-i$, Proposition 4.1 gives $E(r^{-s})\leq K_s(j-i)^{-s}$ for $s<\beta+1$, uniformly in $N$, and the same holds for $j-i>N$, since $r$ is then at least $(j-i)/2-1$. On the other hand, the circular ensembles converge to $Sine_\beta$, and since the average numbers of points in the intervals converge too, this holds as well for these processes seen from a typical point, see \cite{vv2}. Thus, as in the proof of Theorem 5.1, we can pass to the limit in the formulas of Theorem 6.1, the sum of the numbers $(j-i)^{-3}$ over $i\leq0<j$ being finite.
\end{proof}

The last estimate can be compared with the results in \cite{ana}, on the correlations of 2 points. For $\beta\to\infty$ the points are at the integers, and both sums are $\sum_n1/n^2=\pi^2/6$. We have checked the first formula with simulations, with $N=60$, for $\beta=6,10$, and both formulas exactly for $N=2$, with the program {\tt circle.py}.

Physically, at density $\rho$ the first formula gives an average force $2A\rho^3\cdot\frac{\pi^2}{6}\cdot\frac{\beta}{\beta-2}$ through a terrace, and since $4\gamma A=\beta(\beta-2)\tau^2$, this is $\frac{\pi^2\tau^2\beta^2}{12\gamma}\rho^3$. This is exactly the pressure given by the free energy in section 1. So, the measure of the coefficient of $\rho^3$ made in \cite{nbe} is a measure of the average force between the steps, and the factor $\beta/(\beta-2)$, which is the same at the edge and far from it, is the increase of this force due to the temperature.

\section{The Gibbs property with repulsion}

We prove now Theorem B. For $k\geq1$ and $s<t$, and for continuous curves $x_1>\ldots>x_k>\Lambda_{k+1}$ on $[s,t]$, we define:
$$W(x)=\int_s^t\left(\frac{\beta}{2}\sum_{l\leq k}x_l+(\beta-2)\sum_{l<l'\leq k}\frac{1}{(x_l-x_{l'})^2}+(\beta-2)\sum_{l\leq k<j}\frac{1}{(x_l-\Lambda_j)^2}\right)dy$$

When the curves cross, or touch each other, we set $W(x)=\infty$. The last sum is infinite, and its convergence is a part of the result.

\begin{theorem}
Let $\beta\geq2$. With probability $1$, the number $W(x)$ is finite for any such curves. Given the curves $\Lambda_j$ with $j>k$, and the values of $\Lambda_1,\ldots,\Lambda_k$ outside $(s,t)$, the law of $\Lambda_1,\ldots,\Lambda_k$ on $[s,t]$ has density
$$\frac{1}{Z}\,e^{-W(x)}$$
with respect to the law of $k$ independent Brownian bridges of variance $4/\beta$, joining the values of these curves at $s$ and $t$, where $Z$ is a normalization constant, satisfying $0<Z<\infty$.
\end{theorem}

\begin{proof}
For finite $N$ the result follows from Theorem 2.2. Indeed, the curves $\Lambda_i^N$ are steps with $\sigma^2=4/\beta$, and $c=\beta N^{-1/3}/4$, centered at $-2N^{2/3}$. The coefficient of the repulsion is $\sigma^2\beta(\beta-2)/4=\beta-2$, and the potential is
$$\frac{\sigma^2c^2}{2}\left(x+2N^{2/3}\right)^2=\frac{\beta}{2}\,x+\frac{\beta}{8N^{2/3}}\,x^2+\frac{\beta}{2}N^{2/3}$$
where the last term is a constant. Let $W^N$ be the corresponding function, with the curves $\Lambda_j^N$.

\medskip

{\em Step 1.} For $\beta=2$ there is no repulsion, and this step is not needed. For $\beta>2$, the curves which are far away do not contribute. Indeed, by Theorem 4.2 with $s=2$, and by stationarity, for any $J\geq2k+2$ we have
$$E\int_s^t\sum_{j>J}\frac{dy}{(\Lambda_{k+1}^N-\Lambda_j^N)^2}\leq K(t-s)\sum_{j>J}\frac{1}{j^{4/3}}\leq\frac{K'(t-s)}{J^{1/3}}$$
uniformly in $N$. Now if $x_1,\ldots,x_k$ are curves on $[s,t]$ which are above $\Lambda_{k+1}^N$, we have $x_l-\Lambda_j^N\geq\Lambda_{k+1}^N-\Lambda_j^N$, and so the contribution to $W^N(x)$ of the curves with $j>J$ is at most $(\beta-2)k$ times the above integral, for any such $x$.

\medskip

{\em Step 2.} By Theorem 3.1, and by the theorem of Skorokhod, we can assume that all the curves $\Lambda_j^N$ converge to $\Lambda_j$, uniformly on the compact intervals, with probability 1. By Step 1 and by Fatou, the integral there, for the curves $\Lambda_j$, is finite, with probability $1$. This gives the finiteness of $W$, because if the curves $x_l$ do not cross, and are at positive distance from $\Lambda_{k+1}$, then the sums over $j\leq J$ are finite too.

\medskip

{\em Step 3.} Let us write the Brownian bridges as fixed bridges from $0$ to $0$, plus the linear functions given by the endpoints, so that the same bridges are used for all the values of $N$. We first look at the curves which touch without crossing. Given 2 bridges, or a bridge and a curve, with different endpoints, let us add to the first bridge $u\theta$, with $u$ being Gaussian, and with $\theta$ being a fixed function, strictly positive inside the interval. Such a Gaussian component can be separated from any bridge, and given the rest, there is only one value of $u$ for which the curves touch without crossing. Thus this has probability $0$.

We conclude that for almost all the bridges, the corresponding curves $x^N\to x$ either cross, and then $W^N(x^N)=\infty$ for $N$ big, or are at positive distance from each other, and from $\Lambda_{k+1}$. In the second case, the terms with $j\leq J$ in $W^N(x^N)$ converge to those in $W(x)$, and by Step 1 the other terms have average at most $KJ^{-1/3}$, uniformly in $N$, and so $W^N(x^N)\to W(x)$ in probability. Also, we have $e^{-W^N(x)}\leq e^{K\sup|x|}$, and this is integrable, uniformly in $N$, when the endpoints are bounded. Thus for any bounded continuous function $\Phi$ of the curves $x$ we have, with $E_0$ being the expectation over the bridges:
$$\frac{E_0[\Phi(x^N)e^{-W^N(x^N)}]}{E_0[e^{-W^N(x^N)}]}\to\frac{E_0[\Phi(x)e^{-W(x)}]}{E_0[e^{-W(x)}]}$$

The convergence is in probability, with respect to the other data. Here we use that the last denominator is not $0$. By Theorem 4.3, and by \cite{cha} when $\beta=2$, the endpoints are different, and $\Lambda_{k+1}$ is below $\Lambda_k$, and so there are curves, with positive probability, for which $W$ is finite. Let now $\Psi$ be a bounded continuous function of the other data, meaning finitely many curves $\Lambda_j$ with $j>k$, and the curves $\Lambda_1,\ldots,\Lambda_k$ outside $(s,t)$, on a bounded interval. For any $N$, the expectation of $\Phi\Psi$ is the expectation of $\Psi$ times the left side, and since these quotients are bounded, we obtain the same formula for the limit curves. This is the result.
\end{proof}

Thus the Airy line ensemble is exactly a family of infinitely many steps, with energy $\mathcal E$, and with a linear potential. For $\beta=2$ there is no repulsion, and what is left is the force $\int\sum x_l$, which comes from the parabola in \cite{cha}, see also \cite{dse}. Here is the formulation with parabolas, for any $\beta$:

\begin{theorem}
Let $\beta\geq2$ and $v\in\mathbb R$, and consider the curves $\Lambda_i(t)+vt^2$. These curves have the same Gibbs property, with the same variance and the same repulsion, and with the coefficient $\beta/2$ of the force being replaced by $(1+v)\beta/2$. In particular:
\begin{enumerate}
\item The curves $\Lambda_i(t)-t^2$ have repulsion, and no force.

\item The steps of a crystal, in the coordinates of the crystal, are given by $\Lambda_i(t)+t^2$, and the force is doubled.
\end{enumerate}
\end{theorem}

\begin{proof}
When adding $vt^2$ to all the curves, the distances between them do not change. The density of a Brownian bridge $x$ of variance $4/\beta$ is formally $\exp(-\frac{\beta}{8}\int x'^2)$, and with $x=u-vt^2$ we have
$$\frac{\beta}{8}\,x'^2+\frac{\beta}{2}\,x=\frac{\beta}{8}\,u'^2-\frac{\beta v}{2}(tu)'+\frac{\beta v}{2}\,u+\frac{\beta}{2}\,u+c(t)$$
where $c(t)$ does not depend on the curve, and where the integral of $(tu)'$ depends only on the endpoints. This computation is made rigorous by the formula of Cameron and Martin, and gives the result. The assertion (1) is obtained with $v=-1$, and (2) is obtained with $v=1$, by using the discussion after Theorem 3.2, and corresponds to the fact that the pressure is $P=2F$.
\end{proof}

Thus we can look at the steps either in the coordinates of the edge, as we do here, or in the coordinates of the crystal, and the Gibbs property is basically the same.

\section{Uniqueness of the equilibrium}

We prove now that the Gibbs property determines the steps. There are trivial ways of having several solutions, as for instance by adding to all the curves the same function $ut+v$, and so we need some assumptions on what happens far from the facet, where the steps should be close to the zeros $0>a_1>a_2>\ldots$ of the Airy function. We recall that $a_i=-(3\pi i/2)^{2/3}(1+O(1/i))$.

\begin{definition}
A family of random continuous curves $X_1>X_2>\ldots$ on the real line is called regular when for some $s>3$, and for any $q\geq1$ and $\delta>0$, we have
$$E|X_i(t)-a_i|^q\leq Ki^{\delta-q/3}\quad,\quad E\left[(X_i(t)-X_j(t))^{-s}\right]\leq Kj^\delta(a_i-a_j)^{-s}$$
for any $i<j$ and any $t$, with $K$ depending only on $q,\delta$.
\end{definition}

The first condition says that the $i$-th step is at its place, up to an error which is the width of a terrace, or a bit more. The second condition says that the steps are not too close to each other. For a regular family the infinite sums in section 7 converge, and so the Gibbs property makes sense.

\begin{proposition}
For $\beta>2$, the Airy line ensemble of parameter $\beta$ is regular.
\end{proposition}

\begin{proof}
The second condition, with $3<s<\beta+1$ and $\delta=0$, follows from Theorem 4.2, since $a_i-a_j$ is at most $K(j^{2/3}-i^{2/3})$. For the first one, by \cite{bey}, for any $\xi>0$ the points $\Lambda_i^N$ with $i\leq N/2$ are at distance at most $N^\xi i^{-1/3}$ from their classical positions, given by the semicircle law, with probability going to $1$. These positions are $a_i+O(i^{-1/3}+i^{4/3}N^{-2/3})$. On the other hand, by \cite{lan} there is a number $\alpha>0$ such that $\Lambda_i$ and $\Lambda_i^N$ can be realized together, with $|\Lambda_i-\Lambda_i^N|\leq N^{-\alpha}$ for any $i\leq N^\alpha$, with probability at least $1-N^{-\alpha}$, for any $N$ big enough. By taking $N$ to be about $i^M$, with $M$ big, and then $\xi=\delta/M$, we obtain that for $i$ big we have
$$P\left(|\Lambda_i-a_i|\leq Ki^{\delta-1/3}\right)\geq\frac{3}{4}$$
for any $\delta>0$. But the law of $\Lambda_i$ is log-concave, as a limit of marginals of log-concave laws, and a log-concave law which has mass $3/4$ on an interval has exponential tails outside it, at the scale of this interval. This gives the estimate for all the moments.
\end{proof}

The idea for proving the uniqueness is very simple. The energy of the steps is a convex function, because $r\to1/r^2$ is convex. Let us take 2 solutions, and let them move towards their equilibrium, with the same noise. Their difference satisfies then an equation without noise, where the steps are connected by springs. Here is a picture of these differences $d_i$, at a fixed time, where we only draw the springs between neighbors:

\begin{center}
\begin{tikzpicture}[xscale=1,yscale=1.15]
\draw[->](.4,0)--(13,0)node[right]{$i$};\draw[->](.4,-.25)--(.4,1.95)node[left]{$d_i$};
\draw[blue]plot coordinates{(1.00,1.50)(1.18,1.40)(1.26,1.45)(1.26,1.25)(1.42,1.36)(1.42,1.16)(1.58,1.27)(1.58,1.07)(1.74,1.18)(1.74,0.98)(1.82,1.03)(2.00,0.93)};
\draw[blue]plot coordinates{(2.00,0.93)(2.18,0.99)(2.19,1.09)(2.33,0.95)(2.35,1.15)(2.49,1.00)(2.51,1.20)(2.65,1.06)(2.67,1.26)(2.81,1.11)(2.82,1.21)(3.00,1.27)};
\draw[blue]plot coordinates{(3.00,1.27)(3.18,1.14)(3.27,1.18)(3.25,0.98)(3.43,1.06)(3.41,0.86)(3.59,0.94)(3.57,0.74)(3.75,0.82)(3.73,0.62)(3.82,0.66)(4.00,0.52)};
\draw[blue]plot coordinates{(4.00,0.52)(4.18,0.57)(4.20,0.66)(4.32,0.50)(4.36,0.70)(4.48,0.54)(4.52,0.73)(4.64,0.58)(4.68,0.77)(4.80,0.61)(4.82,0.71)(5.00,0.75)};
\draw[blue]plot coordinates{(5.00,0.75)(5.18,0.67)(5.25,0.74)(5.27,0.54)(5.41,0.67)(5.43,0.47)(5.57,0.61)(5.59,0.41)(5.73,0.54)(5.75,0.34)(5.82,0.41)(6.00,0.33)};
\draw[blue]plot coordinates{(6.00,0.33)(6.18,0.34)(6.21,0.44)(6.31,0.26)(6.37,0.45)(6.47,0.27)(6.53,0.46)(6.63,0.29)(6.69,0.47)(6.79,0.30)(6.82,0.39)(7.00,0.41)};
\draw[blue]plot coordinates{(7.00,0.41)(7.18,0.36)(7.24,0.44)(7.28,0.25)(7.40,0.41)(7.44,0.21)(7.56,0.37)(7.60,0.18)(7.72,0.34)(7.76,0.14)(7.82,0.22)(8.00,0.18)};
\draw[blue]plot coordinates{(8.00,0.18)(8.18,0.18)(8.22,0.27)(8.30,0.09)(8.38,0.28)(8.46,0.10)(8.54,0.28)(8.62,0.10)(8.70,0.28)(8.78,0.10)(8.82,0.19)(9.00,0.20)};
\draw[blue]plot coordinates{(9.00,0.20)(9.18,0.17)(9.23,0.26)(9.29,0.07)(9.39,0.24)(9.45,0.05)(9.55,0.22)(9.61,0.03)(9.71,0.20)(9.77,0.01)(9.82,0.10)(10.00,0.08)};
\draw[blue]plot coordinates{(10.00,0.08)(10.18,0.08)(10.22,0.17)(10.30,-0.01)(10.38,0.17)(10.46,-0.01)(10.54,0.17)(10.62,-0.01)(10.70,0.17)(10.78,-0.01)(10.82,0.08)(11.00,0.08)};
\draw[blue]plot coordinates{(11.00,0.08)(11.18,0.07)(11.22,0.16)(11.30,-0.03)(11.38,0.15)(11.46,-0.04)(11.54,0.14)(11.62,-0.04)(11.70,0.13)(11.78,-0.05)(11.82,0.04)(12.00,0.03)};
\foreach \x/\y in{1/1.50,2/0.93,3/1.27,4/0.52,5/0.75,6/0.33,7/0.41,8/0.18,9/0.20,10/0.08,11/0.08,12/0.03}\fill[magenta](\x,\y)circle[radius=.07];
\end{tikzpicture}
\end{center}

Since both families are close to the zeros of the Airy function, the points at right are almost fixed, at the height $0$. The springs can be extended only if they receive energy from there, and we will see that what comes from far away is very small, and that this forces all the differences to vanish. Here is the precise statement that we need, where $B$ is the force which acts on a system whose position is $Y$:

\begin{proposition}
Let $Y,B$ be random vectors in $\mathbb R^M$, with $Y$ having a log-concave density and finite moments, and with $B$ being in $L^p$, for some $p>1$, and assume that we have
$$E[\partial_m\varphi(Y)]=E[\varphi(Y)B_m]$$
for any $m$, and any smooth function $\varphi$ with compact support. Let $Y',B'$ be vectors with the same properties. Then for any numbers $w_m\geq0$, any increasing Lipschitz function $g$ with $g(0)=0$, and any $\varepsilon>0$, there is a joint law for $(Y,B)$ and $(Y',B')$ such that:
$$\left|E\sum_mw_m\,g(Y_m-Y'_m)(B_m-B'_m)\right|\leq\varepsilon$$
Also, when everything depends on parameters, this law can be chosen to depend on them in a measurable way.
\end{proposition}

\begin{proof}
Let $V=Y+\eta Z$, with $\eta>0$, and with $Z$ being a standard Gaussian vector, independent from $Y,B$. This vector has a smooth density $\rho$, and by using our assumption for the Gaussian functions, we have $-\nabla\log\rho(v)=b(v)$, with $b(v)=E(B|V=v)$. The function $\rho$ is log-concave, by \cite{pre}, and $\rho(v)e^{|v|^2/2\eta^2}$ is an average of exponentials, and so is log-convex. Thus the derivative of $b$ is between $0$ and $\eta^{-2}$, and $b$ is a Lipschitz function. We do the same for $Y',B'$, and we consider the equations
$$dV=-b(V)du+\sqrt2\,dW\quad,\quad dV'=-b'(V')du+\sqrt2\,dW$$
with the same noise $W$, started from independent variables with the above laws. These laws do not depend on the time $u$. The difference $V-V'$ has no noise, and with $G$ being the primitive of $g$, vanishing at $0$, we have:
$$\frac{d}{du}\sum_mw_mG(V_m-V'_m)=-\sum_mw_m\,g(V_m-V_m')(b_m(V)-b'_m(V'))$$

Let us integrate this over $[0,S]$, take expectations, and divide by $S$. At left we obtain at most $K/S$, since $G(d)\leq Kd^2$, and the second moments do not depend on time. Thus, by averaging over $[0,S]$ the joint laws of $(V,V')$, we obtain a joint law, with the correct marginals, for which the average of the sum at right is at most $K/S$. Given $V$ and $V'$, we choose $(Y,B)$ and $(Y',B')$ independently, according to their conditional laws. Since $b(V)=E(B|V)$, we can replace $b(V),b'(V')$ by $B,B'$ in the above average. Finally, $|V-Y|=\eta|Z|$, and so when replacing $V-V'$ by $Y-Y'$ the error is at most $K\eta$, by the H\"older inequality. With $S$ big and $\eta$ small we obtain the result, and everything is measurable.
\end{proof}

We can now prove our main result in this section. Observe that we do not assume that the curves are stationary, and so this is a part of the result:

\begin{theorem}
Let $\beta>2$. Then the Airy line ensemble of parameter $\beta$ is the unique regular family of curves, in law, having the Gibbs property in Theorem $7.1$.
\end{theorem}

\begin{proof}
Let $X,X'$ be 2 such families, and let $d_i=X_i-X_i'$. We denote by $\nu=4/\beta$ the variance, and by $h(r)=2(\beta-2)/r^3$ the force. We fix $n$, and we look at the curves with $i\leq n$ on the interval $[-n,n]$, given the other data, meaning the curves with $i>n$, and the values of all the curves outside $(-n,n)$. We take these other data to be independent, for $X$ and $X'$.

\medskip

{\em Step 1.} We cut $[-n,n]$ into small equal pieces, and we write each curve as $y+z$, with $y$ being linear on each piece, and $z$ vanishing at the endpoints of the pieces. Let $Y$ be the vector formed by the values $y_i(t_m)$, with $i\leq n$, and with $t_m$ being the points of the subdivision, inside the interval. For Brownian bridges, $z$ is independent from $Y$, and so by Theorem 7.1 the law of $(Y,z)$ has density proportional to $e^{-H}$, with
$$H(Y,z)=\sum_{i,m}\frac{(y_i(t_{m+1})-y_i(t_m))^2}{2\nu(t_{m+1}-t_m)}+W(y+z)$$
with respect to the Lebesgue measure, times the law of the bridges $z$. We take $B$ to be the gradient of $H$ with respect to $Y$. Let us verify the assumptions in Proposition 8.3. Since $W$ is convex, the law of $(Y,z)$ is log-concave, and so is the law of $Y$, by the results in \cite{bor}, \cite{pre}. For the integration by parts, we fix $z$, and all the coordinates of $Y$ except one. The possible values of this coordinate form an interval, and it is enough to know that $H$ goes to $\infty$ at the endpoints of this interval. But there 2 curves touch, and since Brownian curves satisfy $r\leq K\sqrt{u\log(1/u)}$ near such a point, with $u$ being the distance to it, and the integral of $1/(u\log(1/u))$ is infinite, we have $W=\infty$. Finally, regarding $B$, its first part is a Gaussian type variable, and its second part is an integral of sums of $h(X_i-X_j)$, whose norm in $L^p$ with $p=s/3$ is at most the sum of the numbers $Kj^\delta(a_i-a_j)^{-3}$, which is finite. This is an average over the other data, and so the norm of $B$ is finite for almost all of them.

\medskip

{\em Step 2.} For $\lambda>0$, we use Proposition 8.3 with the function $g$ which vanishes on $[-\lambda,\lambda]$, and which is $d-\lambda$ for $d\geq\lambda$, and $d+\lambda$ for $d\leq-\lambda$. Let $G$ be its primitive, and let $w$ be a smooth function with values in $[0,1]$, which equals $1$ on $[-1/2,1/2]$, and $0$ outside $(-1,1)$. By choosing the bridges $z$ according to their conditional laws, we obtain a joint law for the whole families $X,X'$ such that:
$$E\sum_{i\leq n}\sum_mw\left(\frac{t_m}{n}\right)g(d_i(t_m))(B_{im}-B'_{im})\leq\frac{1}{n}$$

{\em Step 3.} Consider first the contribution of the quadratic part of $H$. This is, with $d_m=d_i(t_m)$ and $w_m=w(t_m/n)$, and with $\alpha$ being the size of the pieces:
$$\frac{1}{\nu\alpha}\sum_{i,m}(d_{m+1}-d_m)(w_{m+1}g(d_{m+1})-w_mg(d_m))\geq\frac{1}{\nu\alpha}\sum_{i,m}(w_{m+1}-w_m)(G(d_{m+1})-G(d_m))$$

Here we have used the convexity of $G$, which gives $g(d_m)(d_{m+1}-d_m)\leq G(d_{m+1})-G(d_m)\leq g(d_{m+1})(d_{m+1}-d_m)$. Let us sum by parts at right. The second differences of $w_m$ are at most $K\alpha^2/n^2$, and there are $2n/\alpha$ points, and so the average of this quantity is at least:
$$-\frac{K}{n}\sum_{i\leq n}\sup_tE(d_i(t)^2)\geq-\frac{K}{n}\sum_{i\leq n}i^{\delta-2/3}\geq-Kn^{\delta-2/3}$$

{\em Step 4.} The contribution of $W$ is an integral over $t$, where the constant force disappears, and where the numbers $w_mg(d_m)$ are replaced by their linear interpolations. When the size of the pieces goes to $0$, these can be replaced by $w(t/n)g(d_i(t))$, up to an error which goes to $0$ for any fixed $n$, by the H\"older inequality. With $r=X_i-X_j$ and $r'=X'_i-X'_j$, what we have is:
$$E\int w\left(\frac{t}{n}\right)\left(\sum_{i<j\leq n}(h(r')-h(r))(g(d_i)-g(d_j))+\sum_{i\leq n<j}(h(r')-h(r))g(d_i)\right)dt$$

We have $r-r'=d_i-d_j$, and since $h$ is decreasing and $g$ is increasing, all the terms of the first sum are positive. A term of the second sum can be negative only when $d_i,d_j$ have the same sign, with $|d_j|>|d_i|>\lambda$, and then it is at least $-(h(r)+h(r'))|g(d_j)|$. Now observe that, since $X,X'$ are regular, for any $q$ the norm of $g(d_j)$ in $L^q$ is at most $K_Mj^{-M}$, for any $M$, because $g(d_j)$ vanishes when $|d_j|\leq\lambda$. By the H\"older inequality, the average of the negative terms is at least:
$$-nK_M\sum_{i\leq n<j}j^{\delta-M}(a_i-a_j)^{-3}\geq-K_Mn^{3+\delta-M}$$

{\em Step 5.} We take $M=4$, and we choose the pieces to be small enough, depending on $n$. By putting everything together, when $n\to\infty$ the average of the first integral in Step 4 goes to $0$, and since its terms are positive, each of them goes to $0$. The laws of $X,X'$ being fixed, the joint laws are tight, and by taking a limit we obtain a joint law for $X,X'$ such that, for almost any $t$, and for any $i<j$:
$$(h(r')-h(r))(g(d_i)-g(d_j))=0$$

Since $h$ is strictly decreasing, in both cases we have $g(d_i)=g(d_j)$. Thus $g(d_i)$ does not depend on $i$, and since $d_j\to0$ in probability when $j\to\infty$, we have $g(d_i)=0$, and so $|d_i|\leq\lambda$, for any $i$. With $\lambda\to0$, and by taking one more limit, we obtain a joint law with $X=X'$, as desired.
\end{proof}

Thus the crystal has only one equilibrium. For $\beta=2$ there are no springs, and the last step of the proof does not work. The uniqueness result there, proved by Aggarwal and Huang \cite{ahu}, needs only an assumption on the first curve, but its proof is much longer. Here is a first consequence, that we will use in section 9:

\begin{theorem}
For $\beta>2$, the Airy line ensemble is ergodic with respect to time translations.
\end{theorem}

\begin{proof}
Let $\Omega$ be an event which is invariant under time translations, with $0<P(\Omega)<1$. For any $\varepsilon>0$ there is an event depending only on finitely many curves, on a bounded interval, which approximates $\Omega$ up to $\varepsilon$, and by invariance we can translate this interval as far as we want. Thus $\Omega$ depends only on the curves outside $[s,t]$, for any $s<t$, up to events of probability $0$. We conclude that the Airy line ensemble conditioned on $\Omega$ has the same Gibbs property. It is also regular, with the constants being divided by $P(\Omega)$. By Theorem 8.4, it has the same law as the Airy line ensemble, and so $P(\Omega)=1$, which is a contradiction.
\end{proof}

As a main application, we can go beyond the exactly solvable model. In a real crystal the potential is not quadratic, and the repulsion is $A/r^2$ only for big distances. Here is what we obtain, with the assumptions being that the energy near the edge is the correct one, and that the steps are at their place:

\begin{theorem}
Let $\beta>2$, and for any $N$ consider $N$ random curves $X_1^N>\ldots>X_N^N$, having the Gibbs property, with variance $4/\beta$, with a potential $U_N(x)$, and with a repulsion $v_N(r)$. Assume that:
\begin{enumerate}
\item $U_N'(x)\to\beta/2$ and $v_N(r)\to(\beta-2)/r^2$, uniformly on the compact subsets of $\mathbb R$ and $(0,\infty)$, and we have $0\leq v_N(r)\leq K/r^2$.

\item The estimates in Definition $8.1$ hold for any $i<j$ and $t$, for $N$ big enough, with constants not depending on $N$, and the average of $\sum_{j>J}(X_i^N-X_j^N)^{-2}$ goes to $0$ with $J\to\infty$, uniformly in $N$ and $t$.

\item For any $k$ the first $k$ curves are tight, on compact intervals, for the H\"older norm of some exponent $\alpha>1/s$.
\end{enumerate}
Then these curves converge in law to the Airy line ensemble of parameter $\beta$.
\end{theorem}

\begin{proof}
By tightness, any sequence has a subsequence which converges in law, uniformly on the compact intervals, and the limit is regular. The limit curves never touch. Indeed, for $r=X_i-X_{i+1}$ the integral of $r^{-s}$ on compact intervals is finite, while near a point where the curves touch we would have $r\leq Ku^\alpha$, with $u$ being the distance to this point, and an infinite integral.

It remains to prove that the limit has the Gibbs property. Let us fix $k$ and $[s,t]$, and for a bounded continuous function $f$ of the first $k$ curves on $[s,t]$, let $Q_N(f)$ be the integral of $fe^{-W^N}$ over the Brownian bridges, with $U_N$ being replaced by $U_N-U_N(0)$. This is a function of the other data. If $g$ is another such function, and $\Psi$ is a bounded continuous function of the other data, the Gibbs property gives:
$$E[\Psi f(X^N)Q_N(g)]=E[\Psi g(X^N)Q_N(f)]$$

When $f,g$ vanish for the curves which are not bounded by a certain constant, only the values of $U_N$ on a compact set appear, and by (1) and (2) we can pass to the limit, as in the proof of Theorem 7.1. Thus the same formula holds for the limit curves, with the functional $Q$ coming from $W$, and so $E(f|\cdot)Q(g)=E(g|\cdot)Q(f)$, where the conditioning is on the other data. Since $0<Q(1)<\infty$, we can let $g$ increase to $1$, and we obtain $E(f|\cdot)=Q(f)/Q(1)$, which is the Gibbs property. By Theorem 8.4 the limit is the Airy line ensemble, and since this does not depend on the subsequence, we obtain the result.
\end{proof}

For instance, if the repulsion is $A/r^2+A'/r^3$ for big distances, then in the units of the edge the second term becomes smaller by a factor $a$, and disappears when the facet is big. What remains to be proved for a given model is that the steps are at their place, which is the condition (2). Such results are known for many models of random matrices, and we believe that here the convexity of the energy should help.

\section{Forces along the steps}

Until now we have looked at the forces at a fixed point of the edge. Let us see now what happens along the edge. For a usual particle the force is the mass times the acceleration. For the steps, which are not differentiable, this cannot hold as such, but we will see that it holds for the correlations. For $i\geq1$ we consider the sum of the positions of the first $i$ steps, and the force which acts on them:
$$S_i=\Lambda_1+\ldots+\Lambda_i\quad,\quad F_i=2(\beta-2)\sum_{l\leq i<j}\frac{1}{(\Lambda_l-\Lambda_j)^3}-\frac{\beta i}{2}$$

By Theorem 5.1 the average of $F_i$ is $0$. We are interested in the following functions, which do not depend on $s$, and which are even functions of $t$:
$$C_{ik}(t)=Cov(S_i(s),S_k(s+t))$$

\begin{theorem}
Let $\beta>2$. The functions $C_{ii}(t)$, with $t>0$, are completely monotone, in the sense that they are averages of functions $e^{-ut}$ with $u>0$, and for any $i,k$ we have
$$C_{ik}'(0^+)=-\frac{2}{\beta}\min(i,k)$$
with the derivative being taken at right.
\end{theorem}

\begin{proof}
For finite $N$ the curves $\Lambda_i^N$ form a reversible Markov process, with generator $L=\frac{\nu}{2}(\Delta+2\nabla w\cdot\nabla)$, where $\nu=4/\beta$, and where $w=\log\psi$. For functions $f,g$ of average $0$ we have $E[f(0)g(t)]=\langle f,e^{tL}g\rangle$, and since $L$ is self-adjoint and negative, this gives the first assertion for finite $N$. The derivative at $0$ is $\langle S_i,LS_k\rangle=-\frac{\nu}{2}E\langle\nabla S_i,\nabla S_k\rangle=-\frac{\nu}{2}\min(i,k)$.

When $N\to\infty$ the laws of $\Lambda_i^N$ are log-concave, and converge, and so their moments and the functions $C_{ik}^N$ converge. Limits of averages of functions $e^{-ut}$ are of the same type, with $u\geq0$. The value $u=0$ does not appear, since by Theorem 8.5 the average of $C_{ii}$ on $[0,T]$ goes to $0$ with $T\to\infty$. Regarding the derivative at $0$, the second derivative of $C_{ik}^N$ is bounded by the variances of $LS_i,LS_k$. With $\partial=\partial_1+\ldots+\partial_i$ we have $LS_i=\nu\partial w$, and by integrating by parts its variance equals
$$-\frac{\nu^2}{2}\,E(\partial^2w)=\frac{\nu^2\beta}{4}\,E\sum_{l\leq i<j}\frac{1}{(\Lambda_l^N-\Lambda_j^N)^2}+\frac{\nu^2i\beta}{8N^{1/3}}$$
which is bounded, by Theorem 4.2, and so the derivative at $0$ passes to the limit.
\end{proof}

Now let us look at the forces. The next result says that the correlations of the forces are the fourth derivatives of those of the positions:

\begin{theorem}
For $\beta>2$ and any $i,k$, the correlations of the positions and of the forces are related by
$$C_{ik}''''(t)=\frac{16}{\beta^2}\,E[F_i(0)F_k(t)]$$
for any $t>0$.
\end{theorem}

\begin{proof}
Let $\varphi$ be a smooth function with compact support, and for a function $f$ of the time let $f(\varphi)=\int f\varphi$. We move the first $i$ curves by $\varepsilon\varphi$. By the Gibbs property, and by integrating by parts in this direction, as in the proof of Theorem 8.4, for any bounded function $\Psi$ of the curves $\Lambda_1,\ldots,\Lambda_i$ outside the support of $\varphi$, and of the other curves, we have:
$$E[\Psi F_i(\varphi)]=-\frac{\beta}{4}\,E[\Psi S_i(\varphi'')]$$

Indeed, the derivative of the energy of the Brownian bridges is $\frac{\beta}{4}\int S_i'\varphi'=-\frac{\beta}{4}S_i(\varphi'')$, and the derivative of $W$ is $-F_i(\varphi)$. Let now $\varphi,\psi\geq0$ have disjoint supports. The function $G_k=F_k+\beta k/2$ is positive, and is in $L^p$ for some $p>1$, by Theorem 4.2. With $\Psi=\min(G_k(\psi),M)$, and with $M\to\infty$, by monotone convergence and by the H\"older inequality we obtain $E[F_k(\psi)F_i(\varphi)]=-\frac{\beta}{4}E[F_k(\psi)S_i(\varphi'')]$. By using the above formula once more, with $F_k(\psi)$, we obtain:
$$E[F_i(\varphi)F_k(\psi)]=\frac{\beta^2}{16}\,E[S_i(\varphi'')S_k(\psi'')]$$

This holds for any such $\varphi,\psi$, and since $C_{ik}$ is smooth for $t>0$, by Theorem 9.1 and by polarization, we obtain the formula in the statement, for almost any $t>0$.

In order to have it for any $t$, let $G_i^M$ be the minimum of $M$ and of the sum of the first $M$ terms of $G_i$. The correlation $E[G_i^M(0)G_i^M(t)]$ is an average of functions $e^{-ut}$ with $u\geq0$, as in the proof of Theorem 9.1. When $M\to\infty$ these functions increase to $E[G_i(0)G_i(t)]$, which is finite for almost any $t$, and since they are decreasing in $t$, the limit is finite for any $t>0$, and is of the same type, and so continuous. The same holds for $G_i+G_k$, and so $E[F_i(0)F_k(t)]$ is a continuous function of $t>0$, and we obtain the result.
\end{proof}

In the units of the crystal, if we denote by $\mathcal F_i$ the total force on the first $i$ steps, and by $C_{ik}$ the correlations of the sums of positions, then the above formula becomes
$$\gamma^2C_{ik}''''(y)=E[\mathcal F_i(0)\mathcal F_k(y)]$$
which does not contain the temperature, and is the law of Newton, for a particle of mass $\gamma$, with $y$ as time, up to the fact that we are in imaginary time. For finite $N$ this comes from the formula $L^2S_k=-\nu F_k$, that we have checked with a computer, for $N=2,3$, with the program {\tt model.py}.

Here is an application, which is a kind of uncertainty relation for the steps. It says that if the first step is well localized, then the other steps must be close to it:

\begin{theorem}
For $\beta>3$ and any $i\geq1$ we have the inequality
$$Var(\Lambda_1+\ldots+\Lambda_i)^2\cdot E\sum_{l\leq i<j}\frac{1}{(\Lambda_l-\Lambda_j)^4}\geq\frac{i^3}{6\beta(\beta-2)}$$
at any fixed time.
\end{theorem}

\begin{proof}
We first work with finite $N$. We have $C_{ii}(t)=\int e^{-ut}d\mu(u)$, with $\mu$ being a positive measure, and let $m_p=\int u^pd\mu(u)$. By the H\"older inequality we have $m_1^3\leq m_0^2m_3$. Here $m_0$ is the variance, and $m_1=2i/\beta$. Regarding $m_3$, let $f=LS_i=\nu\partial w$, with $\partial=\partial_1+\ldots+\partial_i$. By Proposition 2.1 we have $Lf=-\nu F_i$, where for finite $N$ the force $F_i$ contains one more term, coming from the quadratic potential, which goes to $0$. We obtain:
$$m_3=\frac{\nu}{2}\,E|\nabla f|^2=-E(f\cdot Lf)=\nu^2E(F_i\,\partial w)=-\frac{\nu^2}{2}\,E(\partial F_i)$$

When 2 points are at distance $r$, the functions $f,\nabla f,F_i$ are $O(r^{-1}),O(r^{-2}),O(r^{-3})$, and so for $\beta>3$ all these integrals converge, and the integrations by parts have terms at the boundary which are $O(r^{\beta-3})$, as in the proof of Theorem 2.3. Now since $\partial F_i=-6(\beta-2)\sum_{l\leq i<j}(\Lambda_l-\Lambda_j)^{-4}$, up to a term which goes to $0$ when $N\to\infty$, we obtain that $m_3$ is $48(\beta-2)/\beta^2$ times the average in the statement. Thus we have
$$\left(\frac{2i}{\beta}\right)^3\leq m_0^2\cdot\frac{48(\beta-2)}{\beta^2}\,E\sum_{l\leq i<j}\frac{1}{(\Lambda_l-\Lambda_j)^4}$$
up to terms which go to $0$, and this gives the result for $N\to\infty$, by using Theorem 4.2 with $4<s<\beta+1$.
\end{proof}

For $i=1$ and $\beta=6$ our simulations, with the program {\tt gaps.py}, give $0.150$ for the square root of the left side, and the square root of the right side is $0.083$. Theorem 9.3 is a lower bound for the fluctuations of the edge, which comes from the mechanics only.

\section{Low temperatures and Airy zeros}

When $T\to0$ the steps become fixed, at the positions which minimize the energy. For a quadratic potential these positions were found by Calogero \cite{ca2}:

\begin{proposition}
For $A,C>0$ the energy $\frac{C}{2}\sum_ix_i^2+\sum_{i<j}\frac{A}{(x_i-x_j)^2}$, with $x_1>\ldots>x_N$, has a unique minimum, at $x_i=(A/C)^{1/4}z_i$, where $z_1>\ldots>z_N$ are the zeros of the Hermite polynomial $H_N$.
\end{proposition}

\begin{proof}
The energy is strictly convex, and so the minimum is unique, and is characterized by the equations $Cx_i=2A\sum_{j\neq i}(x_i-x_j)^{-3}$. Thus we must prove that $\sum_{j\neq i}(z_i-z_j)^{-3}=z_i/2$. For this purpose, let us write, around a zero $z$ of $H_N$:
$$\frac{H_N(z+u)}{uH_N'(z)}=1+c_1u+c_2u^2+c_3u^3+\ldots$$

The logarithm of this function is a constant plus $\sum_j\log(1+\frac{u}{z-z_j})$, and by taking the coefficient of $u^3$ we obtain $\frac{1}{3}\sum_j(z-z_j)^{-3}=c_3-c_1c_2+\frac{1}{3}c_1^3$. On the other hand, from $H_N''=2xH_N'-2NH_N$ we obtain $c_1=z$, then $c_2=(2z^2+1-N)/3$, and $c_3=(2z^3+3z-2Nz)/6$. Thus the above quantity is $z/6$, as desired.
\end{proof}

At the edge, the zeros of the Hermite polynomials become the zeros of the Airy function $Ai$, which satisfies $Ai''(x)=xAi(x)$. Let us denote them by $0>a_1>a_2>\ldots$, the first ones being $-2.338$, $-4.088$, $-5.521$, $-6.787$. The following formulas are known, see \cite{bro}, and we include a proof, which is as the one above:

\begin{theorem}
The zeros of the Airy function satisfy, for any $i$:
$$\sum_{j\neq i}\frac{1}{(a_i-a_j)^2}=-\frac{a_i}{3}\quad,\quad\sum_{j\neq i}\frac{1}{(a_i-a_j)^3}=\frac{1}{4}\quad,\quad\sum_{j\neq i}\frac{1}{(a_i-a_j)^4}=\frac{a_i^2}{45}$$
In particular $\sum_{l\leq i<j}(a_l-a_j)^{-3}=i/4$, which is the limit of Theorem $5.1$ when $\beta\to\infty$.
\end{theorem}

\begin{proof}
The Airy function is entire, of order $3/2$, and so $Ai(x)=Ai(0)e^{cx}\prod_j(1-\frac{x}{a_j})e^{x/a_j}$, for a certain constant $c$. Around a zero $a=a_i$, from $Ai''=xAi$ we obtain:
$$\frac{Ai(a+u)}{uAi'(a)}=1+\frac{a}{6}\,u^2+\frac{1}{12}\,u^3+\frac{a^2}{120}\,u^4+O(u^5)$$

The logarithm of this function is $\frac{a}{6}u^2+\frac{1}{12}u^3-\frac{a^2}{180}u^4+O(u^5)$, and by using the above product it is equal as well to a linear function plus $\sum_{j\neq i}[\log(1+\frac{u}{a-a_j})-\frac{u}{a-a_j}]$, where the sum converges. The coefficient of $u^2$ gives $-\frac{1}{2}\sum_{j\neq i}(a-a_j)^{-2}=\frac{a}{6}$, the coefficient of $u^3$ gives $\frac{1}{3}\sum_{j\neq i}(a-a_j)^{-3}=\frac{1}{12}$, and the coefficient of $u^4$ gives $-\frac{1}{4}\sum_{j\neq i}(a-a_j)^{-4}=-\frac{a^2}{180}$. Finally, by summing the second formula over the first $i$ zeros, the terms coming from pairs of such zeros cancel.
\end{proof}

We have checked these formulas with 9 digits, with the program {\tt zeros.py}. So, with infinitely many steps, pushed by a force $F>0$, and repelling each other, we have an equilibrium at the following positions:
$$x_i=\left(\frac{A}{2F}\right)^{1/3}a_i$$

Here is a picture of the Airy function, with the corresponding staircase, where at each zero there is a step. This is the profile of a crystal at $T=0$, near the edge of a facet:

\begin{center}
\begin{tikzpicture}[xscale=1.1,yscale=1.5]
\draw[->](-10.6,0)--(2.3,0);
\draw[blue,thick]plot[smooth]coordinates{(-10.4,-0.287)(-10.2,-0.154)(-10.0,0.040)(-9.8,0.219)(-9.6,0.315)(-9.4,0.293)(-9.2,0.165)(-9.0,-0.022)(-8.8,-0.202)(-8.6,-0.313)(-8.4,-0.320)(-8.2,-0.222)(-8.0,-0.053)(-7.8,0.133)(-7.6,0.278)(-7.4,0.341)(-7.2,0.306)(-7.0,0.184)(-6.8,0.012)(-6.6,-0.164)(-6.4,-0.297)(-6.2,-0.356)(-6.0,-0.329)(-5.8,-0.224)(-5.6,-0.068)(-5.4,0.103)(-5.2,0.253)(-5.0,0.351)(-4.8,0.380)(-4.6,0.337)(-4.4,0.234)(-4.2,0.089)(-4.0,-0.070)(-3.8,-0.219)(-3.6,-0.335)(-3.4,-0.403)(-3.2,-0.417)(-3.0,-0.379)(-2.8,-0.295)(-2.6,-0.179)(-2.4,-0.043)(-2.2,0.096)(-2.0,0.227)(-1.8,0.341)(-1.6,0.430)(-1.4,0.492)(-1.2,0.526)(-1.0,0.536)(-0.8,0.524)(-0.6,0.495)(-0.4,0.454)(-0.2,0.406)(-0.0,0.355)(0.2,0.304)(0.4,0.255)(0.6,0.210)(0.8,0.170)(1.0,0.135)(1.2,0.106)(1.4,0.082)(1.6,0.063)(1.8,0.047)(2.0,0.035)};
\draw[magenta,thick](2,2.9)--(-2.338,2.9)--(-2.338,2.6)--(-4.088,2.6)--(-4.088,2.3)--(-5.521,2.3)--(-5.521,2)--(-6.787,2)--(-6.787,1.7)--(-7.944,1.7)--(-7.944,1.4)--(-9.023,1.4)--(-9.023,1.1)--(-10.04,1.1)--(-10.04,.8)--(-10.5,.8);
\foreach \x/\y in{-2.338/2.6,-4.088/2.3,-5.521/2,-6.787/1.7,-7.944/1.4,-9.023/1.1,-10.04/.8}{\draw[dashed](\x,0)--(\x,\y);\fill(\x,0)circle[x radius=.045,y radius=.033];}
\node[above]at(.2,2.9){facet};\node[below]at(-2.338,0){\small$a_1$};\node[below]at(-3.95,0){\small$a_2$};\node[blue]at(1.3,.55){$Ai$};
\end{tikzpicture}
\end{center}

Is this the only equilibrium? We have the following result, where the assumption means that far from the facet the steps are as they should be:

\begin{theorem}
Let $A,F>0$, and let $x_1>x_2>\ldots$ be such that the force on each step vanishes, in the sense that
$$\sum_{j>i}\frac{2A}{(x_i-x_j)^3}-\sum_{j<i}\frac{2A}{(x_j-x_i)^3}=F$$
for any $i$, and such that $x_i-(A/2F)^{1/3}a_i\to0$. Then $x_i=(A/2F)^{1/3}a_i$, for any $i$.
\end{theorem}

\begin{proof}
Let $x_i'$ be the second family, which satisfies the same equations, by Theorem 10.2, and let $d_i=x_i-x_i'$. Assume that some number $d_i$ is strictly positive. Since $d_i\to0$, there is an index $i$ for which $d_i$ is maximal. We have then $x_i-x_j\geq x_i'-x_j'$ for $j>i$, and $x_j-x_i\leq x_j'-x_i'$ for $j<i$. Thus each term of the left side of the equation for $x$ is at most the corresponding term for $x'$. Since the total is the same, all these inequalities are equalities, and so $d_j=d_i$ for any $j$, which contradicts $d_j\to0$. In the same way, no number $d_i$ can be strictly negative.
\end{proof}

We can compare this with the model where only the neighboring steps repel each other. There, each terrace supports the force of the steps before it, and its width is $(2A/iF)^{1/3}$. In units of $(A/2F)^{1/3}$, the first terraces are as follows:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
terrace & $1$ & $2$ & $3$ & $4$\\
\hline
all the steps & 1.750 & 1.433 & 1.266 & 1.157\\
\hline
neighbors only & 1.587 & 1.260 & 1.101 & 1.000\\
\hline
\end{tabular}
\end{center}

The ratio is $1.10$ for the first terrace, and grows slowly to $(\pi^2/6)^{1/3}=1.18$, which is what we obtain from $\sum_n1/n^2=\pi^2/6$, when the steps have constant density. Now let us see what happens at small temperatures. The result below was found in \cite{eps}, see also \cite{cls}, \cite{tls}, and we include a proof, for completeness:

\begin{theorem}
For $\beta\to\infty$ we have $\Lambda_i\to a_i$, and the variables $\sqrt\beta(\Lambda_i-a_i)$, at a fixed time, converge in law to centered Gaussian variables with covariance
$$K_{ij}=4\int_0^\infty\varphi_i(x)^2\varphi_j(x)^2dx\quad,\quad\varphi_i(x)=\frac{Ai(x+a_i)}{Ai'(a_i)}$$
with $\varphi_i$ being the normalized eigenfunctions of the operator $-\frac{d^2}{dx^2}+x$ on $[0,\infty)$.
\end{theorem}

\begin{proof}
The numbers $-\Lambda_i$ are the eigenvalues of $H_0+\varepsilon B'$, where $H_0=-\frac{d^2}{dx^2}+x$, and $\varepsilon=2/\sqrt\beta$. By \cite{rrv}, with probability 1 the quadratic form $f\to\int f^2dB$ is bounded by $\delta\langle H_0f,f\rangle+K_\delta\|f\|^2$, for any $\delta>0$, with $K_\delta$ depending on $\delta$ and on the noise. Thus we have an analytic family of quadratic forms, in the sense of Kato, and since the eigenvalues of $H_0$ are simple, each eigenvalue is analytic in $\varepsilon$, near $0$, with derivative $\int\varphi_i^2dB$. This gives $-\Lambda_i=-a_i+\varepsilon\int\varphi_i^2dB+O(\varepsilon^2)$, with probability 1, and we obtain the result. Regarding the last assertion, the eigenfunctions of $H_0$ are the functions $Ai(x+a_i)$, and $Ai'^2-xAi^2$ has derivative $-Ai^2$, so that the integral of $Ai(x+a_i)^2$ is $Ai'(a_i)^2$.
\end{proof}

By computing these integrals, with the program {\tt zeros.py}, we obtain the following numbers $K_{ij}$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|}
\hline
 & $j=1$ & $j=2$ & $j=3$ & $j=4$\\
\hline
$i=1$ & 1.670 & 0.631 & 0.431 & 0.337\\
\hline
$i=2$ & 0.631 & 1.164 & 0.540 & 0.392\\
\hline
$i=3$ & 0.431 & 0.540 & 0.945 & 0.481\\
\hline
$i=4$ & 0.337 & 0.392 & 0.481 & 0.814\\
\hline
\end{tabular}
\end{center}

Thus the variance of the first step is about $1.670/\beta$, and the steps are positively correlated. Also, the variance of the first terrace is about $(1.670+1.164-2\cdot0.631)/\beta=1.572/\beta$, while its average width is $1.750$. In the units of the crystal, since $\beta\tau\to2\sqrt{\gamma A}$, the variances are proportional to the temperature, as they should be for a system of springs.

We can go further, and look at the small oscillations of the whole staircase around the Airy zeros. When $\beta\to\infty$, by developing the energy at order $2$, a deformation $d_i(t)$ of the staircase is in equilibrium when $d_i''=24\sum_{j\neq i}(d_i-d_j)/(a_i-a_j)^4$, in the units of the edge. These equations say that each step moves as if it was connected by springs to all the other ones, and they can be solved exactly, with the Airy function again:

\begin{theorem}
For $x\geq0$, the numbers $\varphi_i(x)=Ai(x+a_i)/Ai'(a_i)$ satisfy, for any $i$:
$$\sum_{j\neq i}\frac{2(\varphi_i(x)-\varphi_j(x))}{(a_i-a_j)^2}=x\varphi_i(x)\quad,\quad\sum_{j\neq i}\frac{24(\varphi_i(x)-\varphi_j(x))}{(a_i-a_j)^4}=x^2\varphi_i(x)$$
Thus the deformations $d_i(t)=\varphi_i(x)e^{-xt}$ are in equilibrium, for any $x>0$.
\end{theorem}

\begin{proof}
The functions $\varphi_i$ form an orthonormal basis of $L^2[0,\infty)$. The coefficients of $x\varphi_i$ and $x^2\varphi_i$ in this basis are known, see \cite{bro}, and are as follows, for $j\neq i$ and for $j=i$:
$$\langle x\varphi_i,\varphi_j\rangle=-\frac{2}{(a_i-a_j)^2}\quad,\quad\langle x\varphi_i,\varphi_i\rangle=-\frac{2a_i}{3}$$
$$\langle x^2\varphi_i,\varphi_j\rangle=-\frac{24}{(a_i-a_j)^4}\quad,\quad\langle x^2\varphi_i,\varphi_i\rangle=\frac{8a_i^2}{15}$$

By Theorem 10.2 we have $-2a_i/3=\sum_{j\neq i}2(a_i-a_j)^{-2}$ and $8a_i^2/15=\sum_{j\neq i}24(a_i-a_j)^{-4}$. Thus our formulas are the decompositions of $x\varphi_i$ and $x^2\varphi_i$ in the basis $(\varphi_j)$. These series converge uniformly in $x$, since the functions $\varphi_j$ are uniformly bounded, and so the formulas hold at any point $x$. The last assertion is clear.
\end{proof}

Here is a picture of the numbers $\varphi_i(x)/x$, for the first 14 steps, with $x=0.5$ and $x=2$:

\begin{center}
\begin{tikzpicture}[xscale=.85,yscale=1.6]
\draw[->](0,0)--(15,0)node[right]{$i$};\draw[->](0,-.45)--(0,1.2);\draw(.06,1)--(-.06,1)node[left]{\small$1$};
\foreach \x in{1,...,14}{\draw(\x,.03)--(\x,-.03);}
\draw[magenta]plot[mark=*,mark size=1.3]coordinates{(1,0.915)(2,0.848)(3,0.794)(4,0.749)(5,0.709)(6,0.673)(7,0.639)(8,0.608)(9,0.579)(10,0.552)(11,0.527)(12,0.503)(13,0.480)(14,0.458)};
\draw[blue]plot[mark=*,mark size=1.3]coordinates{(1,0.314)(2,-0.107)(3,-0.213)(4,-0.208)(5,-0.162)(6,-0.103)(7,-0.045)(8,0.007)(9,0.049)(10,0.082)(11,0.105)(12,0.120)(13,0.127)(14,0.128)};
\node[magenta]at(7,.95){\small$x=0.5$};\node[blue]at(2.1,.35){\small$x=2$};
\end{tikzpicture}
\end{center}

When $x\to0$ we have $\varphi_i(x)/x\to1$, and so all the steps move together, and these are the deformations which cost the least energy.

By using these deformations, and the forces in section 9, we can compute the correlations along the steps, at low temperatures. Gorin and Kleptsyn \cite{gkl} have done this by taking first $\beta\to\infty$, and then $N\to\infty$. For the crystal we need to do it in the other order, and the result is the same:

\begin{theorem}
For $\beta\to\infty$, the covariance of $\sqrt\beta(\Lambda_i(0)-a_i)$ and $\sqrt\beta(\Lambda_k(t)-a_k)$ converges to
$$J_{ik}(t)=2\int_0^\infty\varphi_i(x)\varphi_k(x)e^{-x|t|}\,\frac{dx}{x}$$
uniformly on the compact intervals, for any $i,k$.
\end{theorem}

\begin{proof}
Let $Y_i=\sqrt\beta(\Lambda_i-a_i)$, and let $K_{ik}(t)$ be the covariance of $Y_i(0)$ and $Y_k(t)$, which depends on $\beta$.

\medskip

{\em Step 1.} By Theorem 10.4 the laws of $Y_i$ converge, and since they are log-concave, their moments are bounded, and $K_{kk}(0)\to4\int\varphi_k^4$. By Theorem 9.1, by taking differences, we have $K_{ik}'(0^+)=-2\delta_{ik}$, and $|K_{ik}'(t)|\leq2$ for any $t>0$, by complete monotonicity and by the Cauchy-Schwarz inequality. Thus from any sequence $\beta\to\infty$ we can extract a subsequence such that $K_{ik}$ converges, uniformly on the compact intervals, for any $i,k$.

\medskip

{\em Step 2.} Let $r_{kj}=\Lambda_k-\Lambda_j$. By using the first formula in the proof of Theorem 9.2, for $F_k$ and $F_{k-1}$, with $\Psi$ being a truncation of $Y_i(0)$, we obtain, for $t>0$:
$$K_{ik}''(t)=-8\left(1-\frac{2}{\beta}\right)Cov\left(Y_i(0),\sqrt\beta\sum_{j\neq k}r_{kj}(t)^{-3}\right)$$

We can replace here $\sqrt\beta\,r_{kj}^{-3}$ by its linear part $-3(Y_k-Y_j)/(a_k-a_j)^4$, in the limit. Indeed, for $k,j$ fixed the error is at most $K\beta^{-1/2}|Y_k-Y_j|^2(1+|r_{kj}|^{-5})$, whose norm in $L^2$ goes to $0$, by Proposition 4.1. As for the sum over $j$ big, with $m=E|r_{kj}|$ the same proposition, and Jensen, give
$$\beta\,Var(|r_{kj}|^{-3})\leq\frac{\beta}{m^6}\left(\frac{(\beta+1)^6\,\Gamma(\beta-5)}{\Gamma(\beta+1)}-1\right)\leq\frac{K}{m^6}$$
for $\beta\geq10$, and by Theorem 5.2 we have $m\geq K|j^{2/3}-k^{2/3}|$, uniformly in $\beta$. Thus the standard deviations have a finite sum, uniformly. So, the limits of $K_{ik}$, that we denote in the same way, satisfy for $t>0$ the following equations, with $K_{ik}'(0^+)=-2\delta_{ik}$:
$$K_{ik}''=24\sum_{j\neq k}\frac{K_{ik}-K_{ij}}{(a_k-a_j)^4}$$

{\em Step 3.} By Theorem 10.5, and since $\int\varphi_i\varphi_k=\delta_{ik}$, the functions $J_{ik}$ satisfy the same equations. Let $w_k=K_{ik}-J_{ik}$, with $i$ being fixed, extended to an even function on $\mathbb R$, which is of class $C^2$, since $w_k'(0)=0$. We have $w_k\to0$ when $k\to\infty$, uniformly in $t$. Indeed, for $K_{ik}$ this follows from $|K_{ik}(t)|^2\leq K_{ii}(0)K_{kk}(0)$ and $\int\varphi_k^4\leq\sup|\varphi_k|^2\to0$, and for $J_{ik}$ it follows from the fact that the functions $\varphi_i(x)e^{-xt}/x$, with $t\geq0$, form together with $0$ a compact subset of $L^2$.

Assume that some $w_k$ takes a strictly positive value. Then for $\varepsilon>0$ small the numbers $w_k(t)-\varepsilon t^2$ have a maximum, bigger than a constant $c>0$ not depending on $\varepsilon$, and with $k$ staying in a finite set. At this maximum we have $w_k\geq w_j$ for any $j$, and $w_j\leq c/2$ for a certain $j$, which does not depend on $\varepsilon$. Thus $w_k''$ is at least a strictly positive constant, not depending on $\varepsilon$, while at a maximum we must have $w_k''\leq2\varepsilon$, which is a contradiction. In the same way, $w_k$ cannot take strictly negative values, and so $K_{ik}=J_{ik}$.
\end{proof}

We can see from here that at low temperatures the correlations of the first step decay as $1/t^2$. Also, with $t=0$ we obtain that the numbers in Theorem 10.4 are given by $K_{ij}=2\int_0^\infty\varphi_i\varphi_j\frac{dx}{x}$ as well, which is an identity from \cite{tls}. We have checked this identity, and the formulas in Theorem 10.5, with the program {\tt zeros.py}.

\section{The edge and first terraces}

We discuss now the laws of the positions of the first steps, for general values of $\beta$. The first step has the law $TW_\beta$, and its tails are known from \cite{dvi}, \cite{rrv}. By translating them in the units of the crystal, we obtain:

\begin{theorem}
In the limit $N\to\infty$, let $x_1$ be the position of the first step, at a fixed point of the edge, and $x_e$ be the edge. Then for $d\to\infty$ we have
$$\log P(x_1-x_e>d)=-(1+o(1))\,\frac{4}{3}\cdot\frac{\sqrt{2\gamma F}}{\tau}\,d^{3/2}$$
which does not depend on the repulsion, and in the other direction:
$$\log P(x_1-x_e<-d)=-(1+o(1))\,\frac{1}{3\beta}\cdot\frac{\gamma F}{\tau^2}\,d^3$$
Thus when the repulsion grows, the first step goes inside the facet with the same difficulty, up to lower order terms, and goes back towards the other steps much more easily.
\end{theorem}

\begin{proof}
By \cite{rrv}, for $u\to\infty$ the probability of $\Lambda_1>u$ is $\exp(-(1+o(1))\frac{2\beta}{3}u^{3/2})$, and the probability of $\Lambda_1<-u$ is $\exp(-(1+o(1))\frac{\beta}{24}u^3)$. With $u=d/a$ and $a^3=\beta^2\tau^2/(8\gamma F)$ we have
$$\frac{2\beta}{3}\,a^{-3/2}=\frac{2\beta}{3}\cdot\frac{\sqrt{8\gamma F}}{\beta\tau}=\frac{4}{3}\cdot\frac{\sqrt{2\gamma F}}{\tau}\quad,\quad\frac{\beta}{24}\,a^{-3}=\frac{1}{3\beta}\cdot\frac{\gamma F}{\tau^2}$$
and this gives the result.
\end{proof}

The first formula has a simple mechanical meaning. A positive curve of energy $\int(\frac{\gamma}{2}x'^2+Fx)dy$ which goes from $0$ to the height $d$, and then back to $0$, has energy at least $2\int_0^d\sqrt{2\gamma Fx}\,dx=\frac{4}{3}\sqrt{2\gamma F}\,d^{3/2}$, and this is the work needed to pull the first step. During this, the other steps do not move, and their repulsion is too small to matter. In the other direction, in order to push the first step back, all the steps must be compressed. The correction to the first formula, computed by Dumaz and Vir\'ag \cite{dvi}, is a factor $d^{-3\beta/4}$, which depends on $\beta$.

Regarding the shape of the laws, we have seen in section 4 that the laws of the positions $\Lambda_i$, and of the widths $\Lambda_i-\Lambda_{i+1}$, are log-concave. Thus their densities have a single maximum, and decay at least exponentially.

For computing these laws, we use the result of Bloemendal and Vir\'ag \cite{bvi}, saying that the distribution function of $\Lambda_1$ is $P(\Lambda_1\leq x)=\lim_{w\to\infty}u(x,w)$, where $u$ is the solution of
$$\frac{\partial u}{\partial x}+\frac{2}{\beta}\cdot\frac{\partial^2u}{\partial w^2}+(x-w^2)\frac{\partial u}{\partial w}=0$$
which goes to $1$ when $x,w\to\infty$, and to $0$ when $w\to-\infty$, with $x$ bounded above. This equation comes from a diffusion, which goes to $-\infty$ in finite time, and is then started again at $+\infty$, and the number of such explosions counts the points $\Lambda_i$ bigger than $x$. With $w=\cot\theta$ we can put several explosions in the same equation, and obtain in this way the laws of $\Lambda_1,\Lambda_2,\ldots$ The program {\tt levels.py} does this, and for $\beta=2,4$ we recover the known values for the laws of Tracy and Widom. The average positions, and the variance of the first step, are as follows, with the last line coming from Theorem 10.4:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$\beta$ & $E(\Lambda_1)$ & $E(\Lambda_2)$ & $E(\Lambda_3)$ & $Var(\Lambda_1)$ & first terrace & second terrace\\
\hline
2 & $-1.771$ & $-3.675$ & $-5.171$ & 0.813 & 1.904 & 1.496\\
\hline
4 & $-2.055$ & $-3.882$ & $-5.346$ & 0.411 & 1.827 & 1.464\\
\hline
5 & $-2.112$ & $-3.923$ & $-5.381$ & 0.330 & 1.811 & 1.458\\
\hline
6 & $-2.150$ & $-3.951$ & $-5.404$ & 0.275 & 1.801 & 1.454\\
\hline
8 & $-2.197$ & $-3.985$ & $-5.433$ & 0.207 & 1.788 & 1.448\\
\hline
$\infty$ & $-2.338$ & $-4.088$ & $-5.521$ & $1.670/\beta$ & 1.750 & 1.433\\
\hline
\end{tabular}
\end{center}

We can see that in units of $a$ the average widths of the terraces depend very little on $\beta$, and that what changes is the fluctuation. For the fluctuation of the terraces we need joint laws, and we have used simulations, with 200000 matrices $H_\beta$ of size 20000, where only the corner matters, with the program {\tt terraces.py}. Here are the histograms of the width of the first terrace, for $\beta=2,4,6$:

\begin{center}
\begin{tikzpicture}[xscale=2.1,yscale=4]
\draw[->](0,0)--(5.1,0);\draw[->](0,0)--(0,.9);
\foreach \x in{0,1,2,3,4}{\draw(\x,.015)--(\x,-.015)node[below]{\small$\x$};}
\draw[brown,thick,dashed]plot[smooth]coordinates{(0,0)(.1,.006)(.3,.044)(.5,.113)(.7,.204)(.9,.296)(1.1,.378)(1.3,.440)(1.5,.476)(1.7,.488)(1.9,.465)(2.1,.425)(2.3,.379)(2.5,.313)(2.7,.260)(2.9,.200)(3.1,.154)(3.3,.115)(3.5,.082)(3.7,.059)(3.9,.040)(4.1,.025)(4.3,.017)(4.5,.010)(4.7,.006)(4.9,.004)};
\draw[blue,thick]plot[smooth]coordinates{(0,0)(.3,.004)(.5,.033)(.7,.106)(.9,.226)(1.1,.377)(1.3,.514)(1.5,.623)(1.7,.657)(1.9,.631)(2.1,.538)(2.3,.433)(2.5,.315)(2.7,.222)(2.9,.140)(3.1,.084)(3.3,.046)(3.5,.025)(3.7,.013)(3.9,.006)(4.3,.001)(4.9,0)};
\draw[magenta,thick]plot[smooth]coordinates{(0,0)(.3,.001)(.5,.009)(.7,.049)(.9,.156)(1.1,.332)(1.3,.539)(1.5,.721)(1.7,.797)(1.9,.745)(2.1,.609)(2.3,.443)(2.5,.284)(2.7,.159)(2.9,.087)(3.1,.041)(3.3,.017)(3.5,.007)(3.9,.001)(4.9,0)};
\node[magenta,right]at(2.05,.72){$\beta=6$};\node[blue,right]at(.55,.52){$\beta=4$};\node[brown,right]at(3,.24){$\beta=2$};
\end{tikzpicture}
\end{center}

The number which matters is the relative fluctuation, which is the standard deviation divided by the average, and which can be measured with no knowledge of the constants of the crystal:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\beta$ & 2 & 4 & 5 & 6 & 8\\
\hline
first terrace & 0.434 & 0.330 & 0.299 & 0.277 & 0.244\\
\hline
second terrace & 0.428 & 0.325 & 0.295 & 0.273 & 0.240\\
\hline
\end{tabular}
\end{center}

For big $\beta$, Theorem 10.4 gives $0.717/\sqrt\beta$ and $0.708/\sqrt\beta$. For $\beta=6$ there are some exact formulas for $TW_\beta$, in terms of equations of Painlev\'e type \cite{gik}, \cite{ipr}, \cite{rum}, and it would be interesting to have such formulas for the terraces too.

Let us go back now to the units of the crystal, where the steps are $x_e+a\Lambda_i(y/b)$, and compare a crystal with repulsion and a crystal without repulsion, having the same stiffness, the same temperature, and a facet of the same curvature. The length $a$ is then proportional to $\beta^{2/3}$, and by using the above tables we obtain the following numbers, where the unit is the length $a$ for $\beta=2$:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\beta$ & 2 & 4 & 5 & 6 & 8\\
\hline
fluctuation of the first step & 0.90 & 1.02 & 1.06 & 1.09 & 1.15\\
\hline
average width of the first terrace & 1.90 & 2.90 & 3.34 & 3.75 & 4.51\\
\hline
average width of the second terrace & 1.50 & 2.32 & 2.69 & 3.02 & 3.65\\
\hline
\end{tabular}
\end{center}

Thus the fluctuation of the first step is almost the same with or without repulsion, and it would be hard to find $\beta$ in this way. The reason is that there are 2 effects, which almost cancel: the repulsion makes the steps more rigid, and at the same time it pushes the other steps away from the first one, which has more space. On the contrary, the first terrace becomes about twice as wide, when $\beta$ goes from $2$ to $6$.

Let us look as well at the correlations along the edge. The widths of the first terrace at 2 points of the edge, at distance $y$ from each other, are correlated, and by Theorem 3.2 the correlation depends only on $y/b$ and on $\beta$. With the program {\tt paths.cpp}, with $N=64$ steps, we find the following correlations, for the first step, and for the width of the first terrace:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$y/b$ & 0.1 & 0.25 & 0.5 & 1 & 2\\
\hline
first step, $\beta=2$ & 0.89 & 0.75 & 0.58 & 0.37 & 0.18\\
\hline
first step, $\beta=6$ & 0.89 & 0.75 & 0.58 & 0.37 & 0.18\\
\hline
first step, $\beta=\infty$ & 0.89 & 0.75 & 0.58 & 0.36 & 0.17\\
\hline
first terrace, $\beta=2$ & 0.76 & 0.52 & 0.29 & 0.10 & 0.02\\
\hline
first terrace, $\beta=6$ & 0.78 & 0.53 & 0.30 & 0.10 & 0.02\\
\hline
first terrace, $\beta=\infty$ & 0.78 & 0.54 & 0.30 & 0.10 & 0.02\\
\hline
\end{tabular}
\end{center}

Here the lines with $\beta=\infty$ come from Theorem 10.6, and are computed by integrating, with the program {\tt zeros.py}. It is remarkable that these limits are so close to the values for $\beta=2$. Here is a picture, with the curves being those for $\beta=\infty$, and the points being the simulations for $\beta=2$:

\begin{center}
\begin{tikzpicture}[xscale=3.3,yscale=2.9]
\draw[->](0,0)--(3.2,0)node[right]{$y/b$};\draw[->](0,0)--(0,1.15);
\foreach \x in{1,2,3}{\draw(\x,.02)--(\x,-.02)node[below]{\small$\x$};}
\foreach \y in{0.5,1}{\draw(.018,\y)--(-.018,\y)node[left]{\small$\y$};}
\draw[magenta,thick]plot[smooth]coordinates{(0,1)(.15,.840)(.3,.711)(.45,.608)(.6,.523)(.75,.453)(.9,.396)(1.05,.348)(1.2,.307)(1.35,.273)(1.5,.244)(1.65,.218)(1.8,.197)(1.95,.178)(2.1,.162)(2.25,.147)(2.4,.135)(2.55,.123)(2.7,.114)(2.85,.105)(3,.097)};
\draw[blue,thick]plot[smooth]coordinates{(0,1)(.15,.688)(.3,.479)(.45,.338)(.6,.242)(.75,.175)(.9,.128)(1.05,.095)(1.2,.071)(1.35,.053)(1.5,.040)(1.65,.031)(1.8,.024)(1.95,.019)(2.1,.015)(2.25,.012)(2.4,.009)(2.55,.007)(2.7,.006)(2.85,.005)(3,.004)};
\foreach \x/\y in{.1/.889,.25/.751,.5/.583,1/.373,2/.180}\fill[magenta](\x,\y)circle[x radius=.016,y radius=.018];
\foreach \x/\y in{.1/.762,.25/.517,.5/.293,1/.104,2/.018}\fill[blue](\x,\y)circle[x radius=.016,y radius=.018];
\node[magenta,right]at(1.1,.42){first step};\node[blue,right]at(.03,.1){\small first terrace};
\end{tikzpicture}
\end{center}

For the first step, all these numbers agree with Theorem 9.1, which gives the slope $-2/\beta$ for the covariance at $0$. For the first terrace the correlations decay fast, with an integral of about $0.9$, when $y/b$ goes from $-\infty$ to $\infty$. So 2 points at distance $b$ are almost independent, and a facet of radius $R$ contains about $2\pi R/b$ independent measurements. Since $b$ is of order $R^{2/3}$, big facets are better, but slowly.

\section{Back to lead}

We need the stiffness $\gamma$ and the constant $A$, for the steps around the facets of type (111) of lead. For the repulsion, \cite{nbe} finds $A=115$ meV\AA\ from the shape of the crystals, and also, by using the theory in \cite{mpa} and some computed values of the surface stress, $A=155$ meV\AA. For the stiffness, \cite{dsc} uses $33.9$ meV/\AA\ at 300 K, and $32.7$ meV/\AA\ at 350 K, while the formula used in \cite{nbe}, which comes from the energy of the kinks, that we take to be 40 meV, and from the vibrations of the atoms, gives $19.5$ meV/\AA\ and $16.8$ meV/\AA. By using all these values, and $\beta=1+\sqrt{1+4\gamma A/\tau^2}$, we obtain the following numbers, with the lengths being in angstroms, for a facet of radius 100 nanometers, and with the last columns being the average width of the first terrace, the same number for $A=0$, and the lower bound in Theorem 5.2:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
$T$ & $\gamma$ & $A$ & $\beta$ & $a$ & $b$ & first terrace & same, for $A=0$ & lower bound\\
\hline
300 & 33.9 & 115 & 5.9 & 13.7 & 165 & 25 & 13 & 19\\
\hline
300 & 33.9 & 155 & 6.7 & 14.8 & 172 & 27 & 13 & 21\\
\hline
300 & 19.5 & 115 & 4.8 & 17.2 & 185 & 31 & 18 & 23\\
\hline
300 & 19.5 & 155 & 5.4 & 18.5 & 192 & 34 & 18 & 25\\
\hline
350 & 32.7 & 115 & 5.2 & 14.2 & 169 & 26 & 14 & 19\\
\hline
350 & 32.7 & 155 & 5.8 & 15.3 & 175 & 28 & 14 & 21\\
\hline
350 & 16.8 & 115 & 4.1 & 18.9 & 194 & 34 & 22 & 24\\
\hline
350 & 16.8 & 155 & 4.5 & 20.2 & 201 & 37 & 22 & 26\\
\hline
\end{tabular}
\end{center}

There is also a direct way. The coefficient of $\rho^3$ in the free energy, divided by $h^3$, was found to be about 16 meV/\AA$^2$ at 350 K, with the values for different crystals going from 13 to 20, and with the formula in section 1 this gives $\beta=4.1$ or $\beta=5.7$, depending on the stiffness. The value at $T=0$ given there is $8.1$, and since the ratio of these numbers is $\beta/(\beta-2)$, we obtain once again $\beta$ close to $4$. These estimates are not independent, because the value $A=115$ comes from the same crystals. Thus with all the reasonable choices of the constants $\beta$ is between $4$ and $7$, and it is clear that the steps of lead are not free, but the precise value is not known, mostly because of the stiffness. Here is $\beta$ as a function of the temperature, with the stiffness from \cite{nbe}, for the 2 values of $A$, and with the points corresponding to the stiffness from \cite{dsc}, for $A=115$:

\begin{center}
\begin{tikzpicture}[xscale=.05,yscale=.62]
\draw[->](240,0)--(425,0)node[right]{$T$};\draw[->](240,0)--(240,7.8)node[above]{$\beta$};
\foreach \x in{250,300,350,400}{\draw(\x,.1)--(\x,-.1)node[below]{\small$\x$};}
\foreach \y in{2,4,6}{\draw(241.5,\y)--(238.5,\y)node[left]{\small$\y$};}
\draw[magenta,thick]plot[smooth]coordinates{(250,5.94)(270,5.41)(290,4.98)(310,4.63)(330,4.33)(350,4.08)(370,3.87)(390,3.67)(410,3.51)};
\draw[blue,thick]plot[smooth]coordinates{(250,6.70)(270,6.08)(290,5.58)(310,5.17)(330,4.83)(350,4.53)(370,4.27)(390,4.05)(410,3.85)};
\draw[dashed](240,2)--(415,2);
\fill[magenta](300,5.93)circle[x radius=1.5,y radius=.12];\fill[magenta](350,5.19)circle[x radius=1.5,y radius=.12];
\node[blue,right]at(262,6.9){\small$A=155$};\node[magenta,below]at(262,5.35){\small$A=115$};\node[above]at(392,2){\small no repulsion};
\end{tikzpicture}
\end{center}

Now let us see what can be expected from an experiment. For a facet of radius 100 nanometers, the length $a$ is between 14 and 20 angstroms, and the first terrace has an average width between 25 and 37 angstroms, which is between 7 and 10 atoms. This can be seen with a microscope, and is big enough for using the repulsion $A/r^2$. Without repulsion the average width would be between 13 and 22 angstroms. By Theorem 5.2, with $F=\gamma\kappa$, the average width must be bigger than
$$\left(\frac{2AR}{\gamma}\right)^{1/3}$$
which is between 19 and 26 angstroms, and this is a prediction which does not depend on any assumption about the temperature, other than equilibrium.

Along the edge, the correlations are given by $b$, which is about 18 nanometers. The edge of our facet has length 628 nanometers, which is about 35 times $b$. We have computed the relative fluctuation of the first terrace on windows of this length, with the programs {\tt paths.cpp} and {\tt windows.py}, by using 128 windows for each $\beta$, and the results are as follows, with the last line containing 90\% of the windows:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$\beta$ & 2 & 4 & 6\\
\hline
average & 0.43 & 0.33 & 0.27\\
\hline
standard deviation & 0.03 & 0.02 & 0.02\\
\hline
interval & $0.38-0.47$ & $0.29-0.37$ & $0.24-0.31$\\
\hline
\end{tabular}
\end{center}

Thus one image, if it is good enough, could distinguish between a crystal with $\beta=6$ and a crystal without repulsion. Around $\beta=5$ an error of $0.02$ on the relative fluctuation means an error of about $0.8$ on $\beta$, and so with 10 such images we would have $\beta$ with an error of about $0.3$. These are of course estimates for our model, and for a real image there are other errors, coming from the fact that the steps are closed, with the stiffness depending on the direction, and from the microscope.

For an experiment, there are several ways of measuring $\beta$, with different needs:

\begin{enumerate}
\item From the macroscopic shape and from the curvature of the facet, by using Theorem 3.3. This needs the stiffness, and is close to what was done in \cite{nbe}.

\item From the average width of the first terraces, by using Theorem 3.2. This needs the stiffness and the curvature.

\item From the relative fluctuation of the first terrace, which needs no constant.

\item From the average $E(D_1)$ of the first terrace, and from the shape. Indeed, $a=(\pi B)^{-2/3}$ does not need the stiffness, and the fluctuations divided by $a$ depend only on $\beta$.
\end{enumerate}

In order to have a good image, the crystal must be in equilibrium, and the steps must not move while the microscope draws the image, which means in practice that the crystal must be cooled very fast before. This was proposed already in \cite{dsc}, for measuring the exponent $1/3$ directly.

What about the time? The exponents in \cite{dsc}, \cite{pds} for the motion of the first step are computed from the exponent $1/3$, and from the way the atoms move from one step to another. We have seen that the exponent $1/3$ does not depend on the repulsion. So if the repulsion does not change the way the atoms move, the same should hold for these exponents, with only the constants in front of them changing, and there is no contradiction between our results and the experiment.

What about the existing experiments? In \cite{dsc} the ratio between the average distance from the first step to the next one and the fluctuation of the first step is said to be between 5 and 10. In our computations this ratio is $2.1$ for $\beta=2$, and $2.9$, $3.2$ and $3.4$ for $\beta=4,5,6$. So the observed values go in the direction of the repulsion. But the fluctuation was measured there during a limited time, and not at equilibrium, and this makes it smaller, and so this is not a proof.

Our model has several limits. The steps are closed curves, and we have replaced them by curves along a line. The repulsion is $A/r^2$ only when the steps are far from each other, and there can be other interactions, coming from the electrons of the metal, which oscillate with the distance. Also, our exact results are for steps in a quadratic potential, and we expect them to hold for real facets because of the uniqueness in section 8, which says that what matters is the energy at the edge. What is missing is the control of the steps which are far away, and here is a precise question, which would close the gap:

\begin{question}
Consider a round crystal with $N$ closed steps, with constant line tension $\gamma$, with the repulsion $A/r^2$, and with fixed volume. When $N\to\infty$, is the first step, after rescaling, as the first curve of the Airy line ensemble, with $\beta=1+\sqrt{1+4\gamma A/\tau^2}$?
\end{question}

Without repulsion, this question is solved for the corner of a cubic crystal at low temperature \cite{fsp}, and for some models of steps above a wall \cite{fsh}, and is open for the Ising model in 3 dimensions. With repulsion we do not know of any result, but Theorem 8.6 shows that, for steps along a line, it is enough to prove that the steps are close to the zeros of the Airy function, and not too close to each other.

Let us discuss as well the role of the long range. For a repulsion which decays faster than $1/r^2$, the steps near the edge, which are far from each other, should not feel it, and one expects the limit to be the one with $\beta=2$. This is the universality in \cite{fps}, and for quantum particles it is explained in \cite{ste}. For $1/r^2$ the repulsion and the entropy have the same scaling, and this is why $\beta$ survives at the edge. The case of repulsion between neighbors only, which appears in many models of crystals, is in between:

\begin{question}
Consider steps with the repulsion $A/r^2$ between neighbors only, pushed by a force $F$. What is the limit at the edge?
\end{question}

Such a limit should exist, with the same exponents, but we do not expect it to be one of the Airy line ensembles above, because at $T=0$ the positions are not the zeros of the Airy function, as we saw in section 10. So even the limit law of the first step should be new.

As a conclusion, lead is a metal where random matrices with $\beta$ around $5$ can be seen, and where the temperature allows one to change $\beta$. The random matrices with $\beta=1,2,4$ come from symmetries, and the other values of $\beta$ are usually considered as a mathematical generalization. In a crystal the situation is different: the value of $\beta$ is given by the elasticity of the metal, and there is no reason for it to be one of these 3 numbers.

\phantomsection
\end{document}